\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=.97in,right=.97in,top=.93in,bottom=.95in,headheight=15pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,fancyhdr,xcolor,microtype}
\usepackage{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{hatwide}{0302}
\pdfglyphtounicode{vextendsingle}{23D0}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracketlefttp}{23A1}
\pdfglyphtounicode{bracketleftex}{23A2}
\pdfglyphtounicode{bracketleftbt}{23A3}
\pdfglyphtounicode{bracketrighttp}{23A4}
\pdfglyphtounicode{bracketrightex}{23A5}
\pdfglyphtounicode{bracketrightbt}{23A6}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdftrailerid{}
\definecolor{navy}{RGB}{20,44,65}
\definecolor{teal}{RGB}{0,99,95}
\definecolor{grey}{RGB}{62,81,97}
\definecolor{baseblue}{RGB}{154,179,197}
\definecolor{pale}{RGB}{232,245,242}
\definecolor{ink}{RGB}{32,48,60}
\definecolor{rust}{RGB}{162,66,32}
\definecolor{rulegrey}{RGB}{200,211,216}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true,
 pdftitle={Testing correlated alphas from a single return panel},
 pdfauthor={Erdit Hoxha},pdfsubject={Finite-sample rank calibration with unknown covariance}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\FDR}{\mathrm{FDR}}
\newcommand{\BH}{\mathrm{BH}}
\newcommand{\BY}{\mathrm{BY}}

\newcommand{\hd}[1]{\par\smallskip{\sffamily\bfseries\color{teal}#1}\enspace}
\newcommand{\titleline}[1]{{\small\sffamily\bfseries\color{teal}#1\par}}
\newcommand{\minor}[1]{\par{\small\color{grey}\raggedright #1\par}}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{9pt}%
\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{navy}#1}}\par\endgroup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\fin}{\hfill$\square$}
\newcommand{\secpage}[1]{\clearpage\section{#1}}
\newcommand{\subpage}[1]{\clearpage\subsection{#1}}
\newcommand{\tbl}[1]{\par\smallskip\refstepcounter{table}{\small\bfseries\color{navy}Table \thetable.\quad #1\par}}
\newcommand{\lead}[1]{\textsf{\bfseries\color{teal}#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\pow}{\mathrm{Pow}}
\newcommand{\FDP}{\mathrm{FDP}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\smallitems}{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}\setlength{\topsep}{1pt}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\Q}{\overline\Phi}

\newcommand{\fig}[1]{\par\smallskip\refstepcounter{figure}{\small\bfseries\color{navy}Figure \thefigure.\quad #1\par}}

\begin{document}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{empty}
\pdfbookmark[1]{Abstract}{abs}
\titleline{MULTIPLE TESTING\quad $\cdot$\quad EMPIRICAL FINANCE\quad $\cdot$\quad DECEMBER 2026}
\vspace{5pt}
{\sffamily\bfseries\color{navy}\fontsize{25}{28}\selectfont
Testing correlated alphas from\\a single return panel\par}
{\large\sffamily\color{teal}False discovery control with unknown covariance and unequal volatilities\par}
\vspace{5pt}
{\sffamily\color{navy}Erdit Hoxha\quad
\small\href{https://orcid.org/0009-0002-3463-0775}{ORCID 0009-0002-3463-0775}\par}
{\small\sffamily\color{grey}AI-generated preprint \textperiodcentered\ Independent human review pending\par}
\vspace{4pt}
{\color{teal}\hrule height 1pt}
\vspace{4pt}

\hd{Abstract.}
A researcher tests $m$ strategy means or regression intercepts using the same months
to estimate returns, volatilities and correlations. We give a two-sided procedure
that keeps every Benjamini--Yekutieli (BY) discovery and adds only
Benjamini--Hochberg (BH) discoveries. With $m_0$ true nulls its false discovery
rate is at most $q m_0/m$ in finite samples under joint orthogonal
invariance in the time dimension. This includes independent
Gaussian rows with arbitrary, possibly singular, cross-sectional covariance.
No reference panel or covariance inverse is required. For positive definite
Gaussian covariance, 2 to 2,000 tests, at least 53 residual degrees of
freedom and $q\le1/2$, the default procedure strictly improves expected
power over BY whenever any effect is nonzero.

We rotate one Student statistic at a time. An unobserved noise projection affects
the transported numerator only to second order in the angle. A comparison of
unions of spherical caps, averaged over the two signs of the pivot, pays for
uncertainty in the remaining projections. For independent columns and dense local alternatives we identify sharp sample-size constants at scale $(\log m)^{3/2}$ for the simultaneous interval rule. A joint bound on the number of missed projections suffices
at order $\log m$. With our defaults this joint rule first becomes possible
at $m=131{,}447$. Under polynomially decaying average absolute correlation,
a prespecified sequence of pilots then recovers the limiting power of BH with
known marginal scales.

In simulations at $q=.05$, mean power across 36 Gaussian designs was
10.06\% for BY, 15.52\% for deterministic calibration, 15.76\% for randomized
calibration and 16.11\% for BH. Fitted dBH reached 16.07\%.
An explicit Gaussian panel with one signal and positive correlations gives
BH with Student p-values an FDR above $q$ at both 1\% and 5\%.
In 1976--2015 the deterministic rule selected 99 of 148 US spreads with five
characteristic controls, versus 75 for BY. Of the 24 additions, 17 earned
positive signed returns in 2016--2025. None passed a separate BY retest.
With the Fama--French five factors and momentum, the two rules selected
55 and 48 over the same training period.

\vfill
\titleline{GUIDE TO THE PAPER}
\begingroup\small
\begin{tabular*}{\linewidth}{@{}p{.27\linewidth}@{\extracolsep{\fill}}lr@{}}
\toprule
\hyperref[sec:model]{Model and rule}&Conditioning, ranks and the finite-sample guarantee&\pageref{sec:model}\\
\hyperref[sec:power]{Power}&Sample size, interval coverage and randomization&\pageref{sec:power}\\
\hyperref[sec:simulation]{Simulations}&Paired comparisons, timing and sensitivity&\pageref{sec:simulation}\\
\hyperref[sec:adverse]{Counterexamples}&Student BH and two fitted conditional procedures&\pageref{sec:adverse}\\
\hyperref[sec:history]{Historical study}&US spreads, held-out returns and retests&\pageref{sec:history}\\
\hyperref[app:upper]{Appendices}&Proofs, comparators and reproducibility&\pageref{app:upper}\\
\bottomrule
\end{tabular*}
\endgroup
\vfill
\panel{\textbf{Scope.} The guarantee concerns zero means and zero intercepts.
It counts a nonzero effect of either sign as a true discovery.
A preselected design is allowed. Serial dependence, month-specific scale
shocks and return-driven choice of the factor universe require separate analysis.}
\vspace{6pt}
\minor{Keywords\quad Student tests, false discovery rate, dependence, rotation tests, asset pricing.}

\secpage{What can be learned from the returns themselves?}\label{sec:intro}

A panel with 2,000 strategy returns and 120 months contains many more covariances
than time points. A discovery rule nevertheless has to decide how many
strategies to keep. This decision matters twice. It sets the cutoff and also
sets the denominator of the false discovery proportion. A group of strategies
exposed to the same shock can move both quantities together.

The Benjamini--Hochberg procedure (BH) \cite{BH} compares ordered p-values
to $qk/m$. The Benjamini--Yekutieli procedure (BY) \cite{BY} divides these
thresholds by $H_m=\sum_{k=1}^m 1/k$. BY works under arbitrary dependence.
Even for Gaussian scores, dependence and nonzero effects can combine to make
the worst-case BH false discovery rate at least a constant times
$q\log(1/q)$ as $q$ decreases and dimension varies \cite{Hworst}. This phenomenon
does not predict the size of the distortion in an ordinary factor panel.
Section~\ref{sec:adverse} gives a finite example with estimated volatilities
and positive correlations. It also gives two failures of fitted procedures.

\subsection{The proposed comparison}

Write $\mathcal H_0$ for the $m_0$ zero effects and $A$ for a random discovery set.
We study
\[
 \FDP(A)=\frac{\#(A\cap\mathcal H_0)}{|A|\vee1},\quad
 \FDR(A)=\E\FDP(A),\quad
 \pow(A)=\E\frac{\#(A\setminus\mathcal H_0)}{m-m_0}
 \quad(m_0<m\text{ for power}).
\]
Our procedure assigns a required rank to each eligible label. We use
\emph{rotation-calibrated ranks} (RCR) for this construction. A deterministic
step-up operation produces a set $A_{\rm D}$. An optional common random draw
can enlarge it to $A_{\rm U}$ with the same error bound. For the same pilot
and tuning constants,
\[
 \boxed{\quad A_{\BY}\subseteq A_{\rm D}\subseteq A_{\rm U}\subseteq A_{\BH},
 \qquad \FDR(A_{\rm D}),\,\FDR(A_{\rm U})\le q\,m_0/m .\quad}
\]
The set inclusions hold on every input. The FDR statement uses the distributional
assumptions in Section~\ref{sec:model}. The guarantee is per analysis. It does
not authorize selection among many analyses after their outcomes are known.

The extension from a Gaussian score to a Student score changes the calibration
problem. Under a null rotation, the other strategies' sample variances move
with their numerators. Freezing either the variance estimates or the correlation
estimates in a Gaussian conditional law would leave that motion unaccounted
for. We bound a full trajectory using the residual geometry of the original
panel. Our proof needs simultaneous coverage along one trajectory at a time.
The budget is independent of the number of grid cells. The joint bound
behind the $\log m$ result needs $H_m>10$ ($m>12{,}366$). The full switch
is stricter. All our empirical comparisons use simultaneous intervals.

\subsection{Relation to existing methods}\label{sec:related}

Conditional calibration \cite{FL} bounds each null's expected contribution to
the FDP. The dBH and dBY constructions use a suitable conditional law.
Lee and Ren \cite{LR} develop a related boost of e-BH \cite{WR}. Both lines
include Student settings with structure on the covariance, such as a known
shape up to scale. We address a panel in which every marginal scale and the
entire correlation matrix can be unknown. A marginal quantile transform of
each Student statistic to a normal score does not identify the joint conditional
law.

Our starting point is the required-rank construction for Gaussian scores
\cite{Hrank}. We use its forced ranks and its integrated maximum of a baseline
charge and a proposed new charge. Its proof for Gaussian scores does not
provide the conditional paths needed here. Ghosh and Sarkar \cite{GS}
use covariance confidence bounds with an independent Wishart matrix in
a normalized Gaussian testing model. Their Section~4 imposes a degrees-of-freedom
condition relative to dimension. Gaussian sample means and a residual Wishart
matrix can indeed be obtained from the same subjects. Here we use studentized
margins throughout and allow $m$ to exceed the residual dimension. Oh
\cite{Oh} studies certification of dependence conditions for weighted tests.

Orthogonal transformations are classical tools for regression tests
\cite{Langsrud}. Related ideas include rotation-based analyses of many
endpoints \cite{Moen} and inference using group invariance and moderated
statistics \cite{IR}. We condition separately for each null, with unrestricted
means in the remaining coordinates. The nuisance parameters on these paths
prevent direct evaluation of the conditional law. The sign calculation in
Section~\ref{sec:reserve} allows a confidence bound to fail on some paths
while keeping the original BY discoveries.

There are several ways to improve on BY. Anchored multiple testing
\cite{Ramdas} gives general improvements under arbitrary dependence.
The randomized release used here is due to Bai and Ramdas \cite{BR} and
Bose and Bartroff \cite{BB}. Its per-coordinate optimality is known.
We include the argument to identify the precise guarantees inherited by
our constructed charges.

In finance, Harvey, Liu and Zhu \cite{HLZ} study historical testing hurdles.
Giglio, Liao and Xiu \cite{GLX} address large-scale alpha inference with
factors and missing observations. Our narrower data setting is a complete,
predefined return panel. The exact null calculation allows an arbitrary
cross-section, while the power calculation needs additional structure.
The empirical exercise uses the US spreads of Jensen, Kelly and Pedersen
\cite{JKP}. An intercept depends on the benchmark specification and need
not measure economic skill.

\subsection{How the procedure works}

Suppose a researcher measures a promising return spread. To decide whether
to keep it, we ask how large the discovery set could be as that spread's
test statistic moves through its entire null distribution. A shared market
shock also moves the remaining spreads. Their residual variances change
with it. The following steps account for both changes.

\begin{enumerate}\smallitems
\item \textbf{Start from two observable lists.} Use the ordinary Student
p-values to obtain BY and BH. Retain the first list. Only strategies
between the two cutoffs require a further calculation.
\item \textbf{Determine the required rank.} For each remaining candidate,
temporarily set its p-value to zero and run BH at a reduced level. The
resulting count is the number of discoveries that would support its
inclusion in the deterministic release.
\item \textbf{Bound its contribution to false discoveries.} Move the
candidate's statistic over a grid of potential null values. A correlation
row and a bound on unobserved projections give simultaneous limits on
the other test statistics along that path. Integrate the largest possible
contribution, charging for both the retained BY list and the proposed
extension.
\item \textbf{Resolve competing rank requirements together.} After ruling
out proposals above budget, find the largest set that supports its own
size. A prespecified randomized version also uses residual budget on
proposals that fall short.
\end{enumerate}

\panel{\textbf{What the results mean.} The finite-sample theorem protects
against false discoveries even when the sample covariance is singular.
The power theorems ask when this protection costs little relative to BH.
The historical exercise asks whether the selected spreads also
earn positive returns in later years.}

\secpage{Model and finite-sample result}
\setlength{\parskip}{3pt}\label{sec:model}

Let $X$ be an $n\times m$ panel and $e=\mathbf1_n/\sqrt n$. Write
\begin{equation}
 X=e\theta^\top+E,\qquad OE\overset{d}=E
       \quad\text{for every orthogonal }O\in\R^{n\times n}.
 \label{eq:model}
\end{equation}
Each column of $E$ has positive norm almost surely, and $\theta$ is fixed.
The condition acts on all columns together. It allows a random common scale
for the entire noise matrix. In particular, it holds for independent centered Gaussian
rows with any common covariance $\Sigma\succeq0$ with positive diagonal.
For an expected-return interpretation assume integrable errors, and for
population volatilities assume finite second moments. With no moment
assumption the tests concern location parameters.
Without controls, $X$ is the return panel, $n=T$ and $\theta_j=\sqrt T\,\mu_j$.

Set $P=I-ee^\top$, $\nu=n-1\ge1$, $b_j=e^\top X_j$, $N_j=\norm{PX_j}$, and
\begin{equation}
 t_j=\sqrt\nu\,b_j/N_j,\qquad p_j=2\overline F_\nu(|t_j|),\qquad
 d_{ij}=\frac{(PX_i)^\top PX_j}{N_iN_j}.
 \label{eq:stats}
\end{equation}
Here $\overline F_a$ is the upper tail of a central Student variable on $a$
degrees of freedom and $c_a(p)=\overline F_a^{-1}(p/2)$. Each $p_j$ for
$\theta_j=0$ is uniform, as shown below. The nulls are two-sided tests of
$\theta_j=0$. The means of the other columns are unrestricted. The assumptions
ensure positive $N_j$ almost surely. Rejecting a negative mean counts as a
discovery, and no bound on errors of sign is asserted.

\subsection{Regression intercepts}

Let $R=\mathbf1_T\mu^\top+F\Gamma+E_0$ with $r$ linearly independent
controls in $F$, excluding a constant. Work conditionally on $F$ and require
the intercept to be identified. Put $P_F=I-F(F^\top F)^{-1}F^\top$,
$\ell=\norm{P_F\mathbf1_T}$, $n=T-r$. Choose an $n\times T$ matrix $Q$
with $QQ^\top=I$, $Q^\top Q=P_F$, $Q\mathbf1_T=\ell e$. Such a matrix
is obtained by choosing an orthonormal basis of the residual space with
first vector $P_F\mathbf1_T/\ell$ and then rotating its coordinates.
For $X=QR$ we have $\theta=\ell\mu$ and $E=QE_0$. Assume \eqref{eq:model}
for this conditional error law. This follows for conditionally independent
centered Gaussian error rows with a common covariance since $QQ^\top=I$.

Indeed $b_j=\mathbf1_T^\top P_F R_j/\ell=\ell\widehat\mu_j$, and $N_j^2$
is the residual sum of squares after fitting both $F$ and the intercept.
Thus \eqref{eq:stats} gives the usual regression $t$ with $\nu=T-r-1$,
and $d_{ij}$ is the correlation of the full regression residuals.
Any two choices of $Q$ agree up to an orthogonal map fixing $e$ and give
the same decisions. Choosing controls from the tested returns requires
checking the conditional model separately.

\subsection{The guarantee}\label{sec:guarantee}
Let $H=H_m$, $\beta=q/m$, $u_j=p_j/\beta$. For any $a>0$ write
\[
 R_a=\max\bigl(\{k\in\{1,\ldots,m\}:\#\{j:u_j\le ak\}\ge k\}\cup\{0\}\bigr),
 \qquad A_a=\{j:u_j\le aR_a\}.
\]
In particular $A_1=A_{\BH}$, $A_{1/H}=A_{\BY}$. The set is empty at rank
zero. These definitions count ties. We have $|A_a|=R_a$ since any excess
would give a larger feasible rank. Write $K_{a,i}$ for $R_a$ with $u_i$
replaced by zero. Then
\begin{equation}
 i\in A_a\quad\Longleftrightarrow\quad u_i\le a K_{a,i},
 \qquad R_a=K_{a,i}\quad\text{on inclusion}.
 \label{eq:restore}
\end{equation}
Forcing cannot lower the rank. If $i$ is selected, every newly feasible larger
rank would already have counted $i$. Conversely $u_i\le aK_{a,i}$ keeps that
forced rank feasible after restoration.

\begin{theorem}[One-panel calibration]\label{thm:finite}
Fix the level, pilot, grid rule, uncertainty budget, choice of bound and
release before examining the responses. These choices may depend on the
dimensions and a fixed design. Under \eqref{eq:model}, the procedure in Sections~\ref{sec:rule}--\ref{sec:cells}
with either uncertainty bound in Sections~\ref{sec:band} and \ref{sec:joint}
gives nonnegative charges $w_i$ satisfying
\[
                  \E w_i\le q/m\qquad(i\in\mathcal H_0).
\]
Its deterministic and randomized releases retain BY, lie within BH and have
FDR at most $qm_0/m$. The result holds for every finite $m$, $n\ge2$ and
$0<q<1$ with the fallback below, including conditionally under the stated
regression model.
\end{theorem}

The active regime for adding discoveries is
\begin{equation}
 m\ge2,\quad q\le1/2,\quad p_*=\nu-1\ge52,\qquad
      [20(m-1)]^2\le(151/100)^{p_*}.
 \label{eq:range}
\end{equation}
This covers $2\le m\le2{,}000$ with $n\ge54$ and $q\le1/2$.
It includes 60 months with five controls. In other cases we give each BY
member charge $1/R_{1/H}$ and every other label zero. Both releases then
equal BY. A null column has uniform direction by orthogonal invariance, so its statistic has the central Student law even for $n=2$. By \eqref{eq:restore} a null charge in this case is bounded by
$\ind\{Hu_i\le m\}/\ceil{Hu_i}$. Uniformity of $p_i$ gives the result because
the integral of this bound over $u_i>0$ is
$\sum_{k=1}^m1/(Hk)=1$.

\begin{proposition}[Strict finite-sample improvement over BY]\label{prop:strict}
Suppose the rows of $E$ are independent Gaussian with a common positive
definite covariance, $2\le m\le2000$, $\nu\ge53$ and $0<q\le1/2$.
With the default box and budget, either release at any allowed pilot has
strictly higher marginal rejection probability than BY for every label.
In particular, expected power is strictly higher whenever a nonnull exists.
\end{proposition}

Appendix~\ref{app:strict} constructs an open set of panels giving an
additional discovery. The gain need not be large. The comparison also
applies to null labels, so BY can have smaller FDR.

\section{From an error budget to a discovery set}\label{sec:rule}

Choose a pilot multiplier $\gamma\in[1/H,1]$ in advance. In the active regime
set
\begin{equation}
 0<\delta\le\frac{1}{4+24H(H-1)},\qquad
 a_0=\frac{\delta(H-1)}{1/4-\delta},\qquad L_0=1-a_0 .
 \label{eq:slack}
\end{equation}
Our choice is the smaller of $1/2000$ and $0.999999/[4+24H(H-1)]$.
Thus $a_0\le1/(6H)$. For $m\le2{,}000$ the choice is $1/2000$ and
$a_0=(H-1)/499$. The deduction $a_0$ will cover possible failure of the
bounds used in the calculation.

\hd{Algorithm.} For each label $i$ form an integer $h_i$, initially $m+1$.
\begin{enumerate}\smallitems
\item Compute BH and BY from \eqref{eq:stats}. Give each BY member
$h_i=R_{1/H}$.
\item For $i\in A_1\setminus A_{1/H}$ compute $D_i=K_{\gamma,i}$. If
$u_i\le D_i$, evaluate the upper price $\widehat C_i$ in \eqref{eq:price}.
Give the label $h_i=D_i$ if $\widehat C_i\le L_0$.
\item Set $w_i=1/h_i$ if $h_i\le m$ and $w_i=0$ otherwise.
Use one of the following releases, chosen in advance.
\end{enumerate}

\hd{Deterministic release.} Take the largest $k$ with at least $k$ labels
satisfying $h_i\le k$, or zero if there is none. Retain precisely those
labels. The final count equals $k$. This keeps BY, and each selected label
satisfies $u_i\le k$ and $1/k\le w_i$. Equivalently it applies e-BH at level
$q$ to $e_i=w_i/\beta$. A group of candidates can fail at the final step if
too few of them qualify to meet their required ranks.

\hd{Randomized release.} Use recertified randomized e-BH
\cite{BR,BB}. Draw one independent $U$ uniformly on $(0,1)$ and include $i$
when
\begin{equation}
 U\le P_i^*,\qquad P_i^*=\min\left(1,\sum_{j=1}^m\min(w_i,w_j)\right).
 \label{eq:lot}
\end{equation}
For every deterministic discovery, at least $k$ charges including its own
are at least $1/k$, so $P_i^*=1$. No zero-charge label can enter.
The randomized count need not reach each selected label's required rank.

To see the conditional accounting, let $N(x)=\#\{i:w_i\ge x\}$ for $x>0$.
Use density $N(x)$ up to the first height $h$ where its integral reaches one,
taking $h=\infty$ if needed and putting leftover mass on the empty set.
At height $x$, select $\{i:w_i\ge x\}$. These sets are nested, and $i$ enters with
probability $\int_0^{w_i\wedge h}N(x)\dd x=P_i^*$, giving exactly
\eqref{eq:lot}. Its conditional expected FDP contribution if null is
$w_i\wedge h$. This simultaneously maximizes each inclusion probability
subject to the individual conditional budgets. Indeed for any such set $S$,
\[
 \Prb(i\in S\mid X)
 =\sum_j\E\left[\frac{\ind\{i,j\in S\}}{1\vee |S|}\,\middle|\,X\right]
 \le\sum_j\min(w_i,w_j).
\]
Consequently the charge inequality in Theorem~\ref{thm:finite} suffices for
both releases by summation. Using a data-chosen fixed cutoff in
\eqref{eq:lot} would change this argument.

\section{Rotating one null through its Student distribution}\label{sec:orbit}

For the rest of the finite-sample proof assume the active regime
\eqref{eq:range}. Fix a true null $i$. The next calculation conditions on the \emph{noise}
Gram matrix $G=E^\top E$, which is generally unobserved. The algorithm will
use only the statistics in \eqref{eq:stats}.

\begin{lemma}[Moving coordinates]\label{lem:haar}
Let $h=PX_i/N_i$, $r_i=\sqrt{G_{ii}}$, and write
$X_i=r_i(z e+w h)$, $w=\sqrt{1-z^2}$. Conditional on $G,h$, write
\begin{equation}
 E_j=A_j(z e+w h)+B_j(w e-z h)+V_j,\quad
 V_j\perp e,h,\qquad A_j=G_{ij}/r_i. \label{eq:frame}
\end{equation}
Then $z$ is a spherical coordinate in dimension $n$, independent of the
whole array $(B_j,V_j)_{j\ne i}$. With
$R_j^2=G_{jj}-A_j^2=B_j^2+\norm{V_j}^2$, the $B_j$ have a joint
representation $B_j=R_j\langle v_j,U_0\rangle$ for fixed unit vectors
$v_j\in\R^\nu$ and a common uniform direction $U_0$ in that space.
\end{lemma}

\begin{proof}
An independent uniform orthogonal transformation leaves $(G,E)$ unchanged
in law. Matrices with the same Gram are related by such a group action,
since an isometry between column spans extends to the ambient space. Thus
the conditional law at fixed $G$ is the uniform orbit law. Equivalently apply
a uniform transformation to any fixed realization of $G$. One construction of
the uniform transformation orthonormalizes independent standard Gaussian
columns, with positive normalizing lengths. Its law is invariant under left
multiplication by orthogonal matrices. For independent copies $O_1,O_2$,
the product $O_1^\top O_2$ has the law of $O_2$ by conditioning on $O_1$.
Conditioning on $O_2$ and transposing shows that it also has the law of
$O_1^\top$. This proves transpose symmetry and hence right invariance.
In particular the conditional orbit law does not depend on the representative.

Choose the first basis vector along the fixed pivot. Its image is uniform
on the sphere. Given that image, complete the frame by orthonormalizing
independent standard Gaussians projected onto its complement. In the
complementary basis starting with $w e-z h$ and completed in
$\{e,h\}^{\perp}$, this is again a uniform orthogonal transformation in
dimension $\nu$, with a law independent of $z,h$. Its first row gives
$U_0$. The $v_j$ are the fixed normalized residual columns, chosen arbitrarily
if $R_j=0$. This construction works at any rank.
\end{proof}

The representation of a uniform direction by a normalized Gaussian also shows
that its first coordinate $z$ is independent of $h$. Thus $t_i=\sqrt\nu\,z/w$
has the central Student law. Given $G,h,B,V$, its sign $s$ is fair, and
$v=p_i/\beta$ has constant density $\beta$ on $(0,1/\beta)$ independently
of $s$. Selection is possible only for $v\le m$.

\subsection{An observable formula up to one scalar}\label{sec:formula}

Use $(z_0,w_0)$ for the observed pivot, given by
$(t_i,\sqrt\nu)/\sqrt{\nu+t_i^2}$. For a proposed $0<v\le m$ on the same ray,
take
\[
  \alpha=\arctan\!\left(\frac{s\,c_\nu(\beta v)}{\sqrt\nu}\right),
  \quad z=\sin\alpha,\quad w=\cos\alpha,\quad
  \Delta=\alpha-\arctan(t_i/\sqrt\nu).
\]
For each $j\ne i$ abbreviate
$d=d_{ij}$, $g=\sqrt{1-d^2}=\norm{V_j}/N_j$ and $\eta=B_j/N_j$.
The signed residual projection at observation gives
$A_j/N_j=(d+\eta z_0)/w_0$. Subtracting the observed numerator from the
new one eliminates $\theta_j$. In units of the observed $N_j$ the new
statistic is
\begin{equation}
 t_j(v)=
 \frac{t_j+\sqrt\nu\{d(z-z_0)-\eta(1-\cos\Delta)\}/w_0}
 {\sqrt{g^2+\{d w/w_0-\eta\sin\Delta/w_0\}^2}} .
 \label{eq:travel}
\end{equation}
Both signs of $d$ matter. The term involving $\eta$ in the numerator
is quadratic near $\Delta=0$, even though the individual projections in
\eqref{eq:frame} change to first order. When $R_j=0$ we have $\eta=g=0$,
$|d|=1$ and denominator $w/w_0>0$. For $R_j>0$, $\norm{V_j}>0$ almost
surely. These observations also remove any need to invert a sample
correlation matrix.

\subsection{Simultaneous intervals for one row}\label{sec:band}

For the simplest version, give every neighbor the same coefficient
\begin{equation}
 \kappa_j=\kappa=
 \frac{c_{\nu-1}(\delta/(m-1))}{\sqrt{\nu-1}},\qquad |\eta|\le g\kappa_j.
 \label{eq:box}
\end{equation}
We call this the box bound. Conditional on $G,h$, for every $R_j>0$,
$\sqrt{\nu-1}\,B_j/\norm{V_j}$ has the central Student law with $\nu-1$
degrees of freedom. The union bound yields coverage at least $1-\delta$.
For $R_j=0$ the inequality is exact. Crucially, the event
$|B_j|\le\kappa\norm{V_j}$ for all neighbors is constant along both signed
paths. The normalization $N_j$ changes with the pivot but cancels in this
event. This is why using the observations that produced the test statistics
does not require a second reference panel.

\subsection{A joint bound on how many intervals can miss}\label{sec:joint}

A simultaneous interval sized for the single largest projection can be costly
when $m$ is very large. A second version allows some misses, counts them
against every favorable rank calculation and uses the observed residual
direction to reduce the remaining radii.

Let $r=(\log H)^2$, $p_*=\nu-1$, and define
\[
 \Psi(x)=\left(1+\frac{\min(x^2,r^2)}{\nu}\right)^{p_*/2},
 \qquad y_j=\sqrt\nu\,d_{ij}/g .
\]
Use $|y_j|=\infty$ if $g=0$. Compute
\begin{align}
 J_i&=\min\left(m-1,\left\lceil
       \frac{w_0^{-p_*}}{\delta\Psi(r)}
       \sum_{j\ne i}\Psi(y_j)\right\rceil\right),\label{eq:J}\\
 \sqrt\nu\,\kappa_j
 &=\begin{cases}
       |z_0y_j|+w_0\sqrt{r^2-y_j^2},&|y_j|\le r,\\
       0,&|y_j|>r .
   \end{cases} \label{eq:joint}
\end{align}

\begin{lemma}[A common event for every pivot position]\label{lem:joint}
Conditional on $G,h$, with probability at least $1-\delta$, at every observation
on both signed paths, at most $J_i$ inequalities $|\eta|\le g\kappa_j$
fail. The allowance and bounds are recomputed at that observation.
\end{lemma}

\begin{proof}
For $R_j>0$ put $a_j=\sqrt\nu A_j/R_j$ and $U_j=\sqrt\nu B_j/\norm{V_j}$.
The squared length of the noise in the rotating plane, relative to the
perpendicular energy, gives the invariant
\[
 Z_j^\circ=\nu\frac{A_j^2+B_j^2}{\norm{V_j}^2}
       =y_j^2+\frac{(U_j+z_0 y_j)^2}{w_0^2},
 \qquad 1+Z_j^\circ/\nu=(1+a_j^2/\nu)(1+U_j^2/\nu).
\]
The coordinate identity follows by writing the projection on $h$
as $A_jw_0-B_jz_0$. If $Z_j^\circ\le r^2$, it gives
$|U_j|\le\sqrt\nu\,\kappa_j$ and hence the desired interval. For $R_j=0$
put $|a_j|=Z_j^\circ=\infty$ and count a possible miss.

The elementary Student bound
\begin{equation}
 2\overline F_d(x)\le(1+x^2/d)^{-d/2},\qquad x\ge0,
 \label{eq:ttail}
\end{equation}
follows by conditioning on an independent $\chi_d^2$ in the denominator,
using $2\Q(y)\le e^{-y^2/2}$ for the standard normal upper tail $\Q$ and
integrating. The normal bound follows by shifting the tail integral by $y$.
Hence $\Prb(|U_j|>x\mid G,h)\le(1+x^2/\nu)^{-p_*/2}$. The product identity
gives $\Prb(Z_j^\circ>r^2\mid G,h)\le\Psi(a_j)/\Psi(r)$.
Markov's inequality bounds the number of exceptions by
$\sum_{j\ne i}\Psi(a_j)/(\delta\Psi(r))$ except on an event of probability
at most $\delta$.

Finally $a_j=(y_j+z_0U_j)/(w_0\sqrt{1+U_j^2/\nu})$.
Cauchy--Schwarz gives
$1+a_j^2/\nu\le(1+y_j^2/\nu)/w_0^2$.
Truncation yields $\Psi(a_j)\le w_0^{-p_*}\Psi(y_j)$, also for infinite
arguments. This bounds the same exceptional count at every position by
\eqref{eq:J}. No independence among the neighbors is required.
\end{proof}

\hd{Which bound is used.}
In the active regime our dimension-based rule uses the joint bound when
\begin{equation}
              \nu<H^2\quad\text{and}\quad\Psi(r)>(2/\delta)^2,
 \label{eq:switch}
\end{equation}
and the box with $J_i=0$ otherwise. The second condition reserves the more
expensive angular calculation for a large range of weights. It fails for
$H\le10$ with our choice of $\delta$, since $\log\Psi(r)\le(\log 10)^4/2
<2\log(4000)$. Consequently all empirical panels below use the box.
The first possible switch is at $m=131{,}447$, $\nu=152$
(Appendix~\ref{app:switch}). Larger $m$ alone does not force it.

\section{Paying for all possible ranks}\label{sec:cells}

Fix the observed pivot sign. On its true path compute forced ranks
$K(v)=K_{1/H,i}(v)$ and $D(v)=K_{\gamma,i}(v)$ from the other transported
scores, with the pivot p-value set to zero. They depend on the nuisance
coordinates. By \eqref{eq:restore} the BY contribution along this path is
$b_s(v)=\ind\{Hv\le K(v)\}/K(v)$. Define
\begin{equation}
 B_s=\int_0^m b_s(v)\dd v,\qquad
 C_s(u)=\int_0^m\max\left\{b_s(v),\frac{\ind\{v\le u\}}{D(v)}\right\}\dd v.
 \label{eq:trueprice}
\end{equation}
These are proof quantities. We bound $C_s(u_i)$ by a finite calculation
using only \eqref{eq:stats}. It covers all points between adjacent grid
values, even if a step-up rank jumps repeatedly.

\subsection{Cell construction}

Start with $[0,.01/H]$ and 63 intervals with geometrically spaced endpoints
from $.01/H$ to $m$. In the joint version insert $v_0=m\exp(-r^2)$ if it
lies strictly between $.01/H$ and $m$. Subdivide each noninitial interval
of that version into equal angular pieces of length at most $r^{-2}$, using
the minimum number of pieces. Convert angles back to $v$ by the central
Student tail. Endpoints have measure zero. For the initial interval use
$(L,U,M)=(1,m,1)$.

For any other cell $I$ let $z,w,\Delta$ range over its arc. For each neighbor
define
\begin{align*}
 x(v)&=\sqrt\nu(z-z_0)/w_0,\qquad
 e_N=\sqrt\nu\,g\kappa_j\max_I(1-\cos\Delta)/w_0,\qquad
 e_D=g\kappa_j\max_I|\sin\Delta|/w_0,\\
 l&=t_j+\min_I d x(v)-e_N,\qquad h'=t_j+\max_I d x(v)+e_N,\\
 l_D&=(|d|\min_I w/w_0-e_D)_+,\qquad h_D=|d|\max_I w/w_0+e_D,\\
 T_j^-&=\frac{\max(0,l,-h')}{\sqrt{g^2+h_D^2}},\qquad
 T_j^+=\frac{\max(h',-l)}{\sqrt{g^2+l_D^2}} .
\end{align*}
The endpoints suffice for each extremum since the arc is on one signed ray
and $|\Delta|<\pi/2$. Formula \eqref{eq:travel} places every covered
$|t_j(v)|$ between these scores. Both denominators are positive,
including when $g=0$.

For $a\in\{1/H,\gamma\}$ and $1\le k\le m$ let $N^\pm_a(k)$ count other
labels with $T_j^\pm\ge c_\nu(aqk/m)$. Compute lower and upper ranks by
taking the largest $k$ satisfying the corresponding inequality
\[
 1+\max(0,N^-_a(k)-J_i)\ge k,\qquad
 1+\min(m-1,N^+_a(k)+J_i)\ge k.
\]
Use $L,U$ for the two BY ranks and $M$ for the pilot lower rank.
Then $1\le L\le\min(U,M)$, and throughout every covered cell
$L\le K(v)\le U$ and $M\le D(v)$. Coverage here allows up to $J_i$
missed intervals. Dependence of $J_i$ on the observation causes no problem
because the bounds hold simultaneously along the path.
At an observation $u$, freeze the computed $J_i$, $\kappa_j$ and $N_j$ for
all trial positions $v$. When the observation itself moves, recompute them.
The latent exception set remains the same.

\subsection{Exact price of a cell envelope}

The test in the algorithm uses
\begin{equation}
 \widehat C_i=\sum_I\int_I
 \max\left\{\frac{\ind\{Hv\le U\}}{\max(L,\ceil{Hv})},
                 \frac{\ind\{v\le u_i\}}{M}\right\}\dd v .
 \label{eq:price}
\end{equation}
On coverage this dominates \eqref{eq:trueprice} at $u_i$.
Indeed if BY rejects, then $K(v)\ge\max(L,\ceil{Hv})$ and $Hv\le U$.
For $I=[a,b]$, let $y=\min(b,\max(a,u_i))$ and
$x=\min(y,\max(a,\min(U,M)/H))$. Put $t=\min(Hs,U)$, $j=\floor{t}$
and define the primitive
\[
 F(s)=\frac1H\begin{cases}
       t/L,&t\le L,\\
       1+H_j-H_L+(t-j)/(j+1),&t>L .
       \end{cases}
\]
This is the integral of the first term from zero to $s$ with the cell's
ranks held fixed. The second term takes over on $(x,y]$ up to ties.
The cell contributes
\[
                F(b)-F(a)+(y-x)/M-F(y)+F(x).
\]
We use the maximum to avoid charging twice for the same null on the
overlap of two possible decisions.

\hd{Computation.}
Sorting once gives all observed forced pilot ranks. For a label of sorted
rank $j$, setting its p-value to zero replaces the first $j$ ordered
normalized p-values by $0,u_{(1)},\ldots,u_{(j-1)}$. A prefix maximum and
the original pilot rank give its forced rank. For each priced label we form
one correlation row and, for each cell, histogram the first rank passed by
each lower and upper score. Cumulative counts give the required ranks.
A streaming implementation with binary search takes $O(nm+C m\log m)$ time per priced label for
$C$ cells, and one row at a time needs $O(m+C)$ extra storage beyond the
panel and cutoffs. Batching rows and caching cutoffs reduce the overhead.
The native code uses a lookup table with local scans. The Python reference
also retains cell diagnostics, at additional storage cost. Neither needs
a full covariance estimate. The theorem concerns exact arithmetic.
The implementation uses floating point, with separate interval checks for
the principal historical decisions.

\section{Why the BY discoveries can all be retained}\label{sec:reserve}

The coverage event can depend on the BY price $B_s$. Multiplying a
good-path bound by $1-\delta$ without addressing this dependence would be
unjustified. We instead exhibit a reserve averaged over signs and orientations.
Its proof uses only the first two BY rank intervals.

\begin{lemma}[Contraction of a union of caps]\label{lem:cap}
For $d\ge2$, let $L_d(t)$ be the upper tail at $t$ of one coordinate of a uniform unit
vector in $\R^d$, and $p=d-1$. Let $E$ be a union of at most $N$ spherical
caps $\langle U,v_j\rangle\ge t_j$ with unit centers. Suppose $F$ contains
the corresponding caps with thresholds at most $\lambda t_j$ for $t_j>0$
and at most $t_j$ otherwise, where $\lambda\ge1$. For $0<h_*<1/\lambda$,
\[
 \Prb(E\cap F)\ge\pi\{\Prb(E)-N L_d(h_*)\},\qquad
 \pi=\frac1\lambda\left[1-(\lambda^2-1)
         \frac{h_*^2}{1-h_*^2}\right]^{p/2}.
\]
\end{lemma}

\begin{proof}
Discard thresholds above $h_*$. A full cap makes the result immediate.
For the others let $\alpha_j=\arccos t_j$. Allocate each point of the
remaining union to the cap maximizing
$\alpha_j-\operatorname{dist}(U,v_j)$, breaking ties by index, with distance
measured in radians along the sphere. Moving toward the assigned center along
a shortest arc increases its depth by exactly the distance moved. Every other
depth increases by at most that much. The assignment therefore persists.
In polar coordinates about each center, its region on a ray is an initial
segment, apart from endpoints of measure zero.

Shrink each positive-threshold cap concentrically to threshold $\lambda t_j$.
Its share retained on each allocated initial segment is at least the share
retained on a full radial segment, since radial area has density proportional
to $\sin^{d-2}(\alpha)$. Those retained portions are disjoint and contained
in $E\cap F$. It remains to bound the full-cap ratio. For $0\le t<1$,
put $w_t=\sqrt{1-t^2}$. Substituting $\sin(\alpha)=w_t y$ gives
\begin{equation}
 L_d(t)=c_d^* w_t^p\int_0^1\frac{y^{p-1}}{\sqrt{1-w_t^2y^2}}\dd y ,
 \label{eq:cap}
\end{equation}
with a constant depending only on $d$. For $0<t\le h_*$ the integrand
at $\lambda t$ divided by that at $t$ is minimized at $y=1$, where it equals
$1/\lambda$. The ratio of the prefactors is at least the bracket in the
claim raised to $p/2$. Nonpositive thresholds require no contraction.
\end{proof}

\begin{lemma}[Reserve from the two signs]\label{lem:reserve}
Under \eqref{eq:range}, for $0\le a\le 1/(6H)$ and each null,
\[
          \E\{\min(1-B_s,a)\mid G,h\}\ \ge\ a/4 .
\]
\end{lemma}

\begin{proof}
The BY envelope $g_0(v)=\ind\{Hv\le m\}/\ceil{Hv}$ dominates $b_s$
and integrates to one. At $v$ let $E_s(v)$ denote the event that some
neighbor reaches the \emph{rank-two threshold} $c_\nu(2\beta/H)$ in
absolute value with sign $s$ for the pivot. Let $E(v)=E_+(v)\cup E_-(v)$.
For independently uniform
\[
             v_1\in[2/(3H),1/H],\qquad v_2\in(1/H,2/H],
\]
consider the following losses against $g_0$.
On $E_s(v_1)$ the forced rank is at least two, losing at least $1/2$.
On $E(v_2)^c$ the forced rank cannot equal two. If it is one, BY misses
the pivot, and if it exceeds two the charge is at most $1/3$. The loss is
at least $1/6$ in either case. A higher crossing need not imply a
rank-two hit. Integrating over the disjoint intervals, of respective lengths
$1/(3H)$ and $1/H$, gives, at fixed orientation and sign,
\[
 \min(1-B_s,a)\ \ge\
     a\,\Prb_{v_1,v_2}\{E_s(v_1)\cup E(v_2)^c\}.
\]
Indeed the untruncated loss dominates $1/(6H)$ times the sum of the two
event probabilities, and the union probability is at most one.

We next compare the two events at fixed $v_1,v_2$, conditioning on $G,h$.
Write $x=|z|$, $w=\sqrt{1-x^2}$. The projection of neighbor $j$'s noise
on $e$ is $Y=A_jsx+B_jw$. Its test passes the rank-two threshold when
\[
        \sqrt\nu\,|\theta_j+Y|\ge c_\nu(2\beta/H)\sqrt{G_{jj}-Y^2}.
\]
Squaring gives an upward-opening quadratic inequality in $Y$. The pass
region is the union of two rays, allowing the whole line. Each ray can be
written $\xi Y\ge b$ with $\xi\in\{-1,1\}$. Allowing either pivot sign turns
this ray into the cap
\[
  \langle U_0,\xi v_j\rangle\ge t(v),\qquad
                t(v)=\frac{b-|A_j|x}{R_j w}.
\]
If $R_j=0$ the inequality is deterministic and a hit at $v_2$ persists at
$v_1$. Since $x_1\ge x_2$ and $w_1\le w_2$, nonpositive thresholds cannot
increase from $v_2$ to $v_1$, and positive thresholds grow at most by the
factor $\lambda=w_2/w_1$.

There are at most $2(m-1)$ caps. Take $d=\nu$, $p=p_*=\nu-1$, and
$L_\nu(h_*)=1/[40(m-1)]$. Equation \eqref{eq:cap} gives
$L_d(t)\le w_t^{d-1}/2$ by comparison with $t=0$. Thus
\[
 \frac{h_*^2}{1-h_*^2}\le [20(m-1)]^{2/p}-1\le .51 .
\]
For the pivot in dimension $\nu+1$ the two tails have ratio
$v_2/v_1\le3$. The integral in \eqref{eq:cap} increases with $w_t$, so
$\lambda\le 3^{1/\nu}\le3^{1/p}$. For $p\ge52$ these bounds ensure
$\lambda h_*<1$ and give
\begin{equation}
 \pi\ \ge\ \frac{[1-.51(3^{2/p}-1)]^{p/2}}{3^{1/p}}
       \ \ge\ \frac{(1-.51\cdot .044)^{26}}{1.022}
       \ >\ \frac{10}{19}. \label{eq:constants}
\end{equation}
For the second inequality $p(3^{2/p}-1)$ decreases by convexity of the
exponential, and $(1-b/p)^p$ increases for fixed $0<b<p$, by differentiating
its logarithm. At $p=52$ use $1.044^{26}>3$ and $1.022^{52}>3$.
Also $1.51^{26}>40000$. The displayed decimals are exact rationals.

Put $p_2=\Prb(E(v_2)\mid G,h)$. Averaging the earlier union indicator
over the fair sign gives one on $E(v_2)^c$ and at least half on
$E(v_1)\cap E(v_2)$. Lemma~\ref{lem:cap} bounds its expectation below by
\[
     1-p_2+\tfrac12\pi(p_2-1/20)\ \ge\ \tfrac12\pi(1-1/20)\ge1/4.
\]
Averaging over the pair of intervals proves the claim.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:finite}]
Conditional on $G,h,B,V,s$, let $I_s$ be the integral of the \emph{assigned}
charge $w_i$ over $0<v\le m$. The conditional expectation of the charge is
$\beta I_s$. On a covered path, any extra offer at position $u$ requires
$C_s(u)\le L_0$. The true $C_s$ is nondecreasing and continuous, since its
increment is at most the length added. If there are offers, take the supremum
$u_*$ of their positions. The assigned charge everywhere is bounded by the
integrand in \eqref{eq:trueprice} at $u_*$, so $I_s\le L_0$. If there are
none, $I_s=B_s$. This argument bounds even offers later removed by the
final rank check.

On a failed path, either type of positive charge is at most
$\ind\{v\le m\}/\ceil v$ by construction, so $I_s\le H$. Denote by
$\mathcal F$ the failure event of the chosen bound. Without assuming any
independence from the baseline price we have
\[
 I_s\le 1-\min(1-B_s,a_0)+(H-1+a_0)\ind_{\mathcal F}.
\]
Using Lemma~\ref{lem:reserve} and $\Prb(\mathcal F\mid G,h)\le\delta$
gives $\E(I_s\mid G,h)\le 1-a_0/4+\delta(H-1+a_0)=1$.
Integration proves the charge claim. The release calculations in
Section~\ref{sec:rule} finish the proof.
\end{proof}

\section{How much history buys power?}\label{sec:power}

The finite-sample guarantee imposes no sparsity condition on dependence.
Power requires a model for the effect sizes and joint fluctuations.
For this section let the transformed noise rows be independent Gaussian
with scales $\sigma_j=\sqrt{\Sigma_{jj}}>0$ and correlations $\rho_{ij}$.
Let $\vartheta_j=\theta_j/\sigma_j$ be uniformly bounded as $m\to\infty$.
These are local alternatives. Without controls a fixed $\vartheta_j$ means
a monthly mean-to-volatility ratio $\vartheta_j/\sqrt{T}$.

Suppose the nonnull fraction tends to $\pi_1>0$, and the empirical law of
their $\vartheta_j$ tends weakly to $P_1$, with $P_1(\R\setminus\{0\})>0$.
Let $P=(1-\pi_1)\delta_0+\pi_1P_1$, where $\delta_0$ here denotes a point
mass. Fix $0<q\le1/2$. For $0<x\le1$ put
\begin{align*}
 c(p)&=\Q^{-1}(p/2),\qquad
 G_\vartheta(p)=\Q(c(p)-\vartheta)+\Q(c(p)+\vartheta),\\
 F(x)&=\int G_\vartheta(qx)\dd P(\vartheta),\qquad
 A(x)=\int G_\vartheta(qx)\dd P_1(\vartheta).
\end{align*}
Use their continuous extensions at zero. For $0<\gamma\le1$, write $r_\gamma$
for the unique positive solution of $F(\gamma r_\gamma)=r_\gamma$.

\begin{theorem}[Power with unknown scales and correlations]\label{thm:upper}
Assume the preceding local model and, for some fixed $\xi>0$,
\begin{equation}
     \mathcal R_m=m^{-2}\sum_{i,j=1}^m|\rho_{ij}|=O(m^{-\xi}).
     \label{eq:weak}
\end{equation}
Use the default $\delta=\min\{1/2000,.999999/[4+24H(H-1)]\}$ and
branch choice \eqref{eq:switch} with $\nu\ge5H_m$ eventually and
$\tau=H_m^{-1/4}$. The following conclusions apply to either release.
\begin{enumerate}\smallitems
\item At a fixed pilot $0<\gamma<1$, the selected set differs from
$\{i:p_i\le q r_\gamma\}$ in $o_{\Prb}(m)$ labels. Its discovery fraction
converges in probability to $F(r_\gamma)$ and its power to $A(r_\gamma)$.
\item With $\gamma_m=1-\tau$ eventually, the selected set differs in
$o_{\Prb}(m)$ labels from both Student BH and the BH rule using the Gaussian
statistics $b_j/\sigma_j$ with known marginal scales. Its power converges
to $A(r_1)>0$. BY power tends to zero.
\end{enumerate}
The same conclusions hold for the box rule alone if $\nu/H_m^{3/2}\to\infty$,
using $\tau=H_m^{-1/4}+\sqrt{H_m^{3/2}/\nu}$ there. The claims concern
the mathematical algorithm, without memory limits, with zero or $o(\tau)$
conservative score and price margins.
\end{theorem}

The proof in Appendix~\ref{app:upper} works with the actual rank envelopes,
including the trivial initial cell. In \eqref{eq:weak} dense weak correlations
and small groups with perfect dependence are both possible. For example,
blocks of size at most $m^{1-\xi}$ with independent blocks suffice. No block
membership enters the rule. A pervasive fixed-strength factor generally
violates \eqref{eq:weak}. Section~\ref{sec:strong} treats one such case.

\subsection{The sharp cost of covering every neighbor}\label{sec:sharp}

Among many strategies a few large sample correlations move with a favorable
pivot. They partly offset the loss from protecting against every hidden
projection. This effect determines a threshold for the box rule.

Use $K$ geometrically spaced intervals after the first cell, with $K=63$
by default. Define
\begin{equation}
 d_K=\max_{0\le j<K}\left\{\frac{j+1}{K}-\left(\frac jK\right)^{3/2}\right\},
 \quad d_\infty=\frac4{27},\quad a_K=\frac{\sqrt2\,d_K}{B}
       \quad(K\text{ finite or infinite}).
 \label{eq:critical}
\end{equation}
Here $B>0$ bounds all $|\vartheta_j|$. Write $F_b(x)$ for $F(x)$ with
$b\ge0$ added to $c(qx)$ in both tails, including for nulls. Thus $F_0=F$.
When $B$ is the upper endpoint of the limiting absolute nonnull shifts
and $b<B$, let $s_b$ be the unique positive root of
$F_b(\gamma s_b)=s_b$ for fixed $0<\gamma<1$. Thus $s_0=r_\gamma$.

\begin{theorem}[Sharp thresholds for the box rule]\label{thm:lower}
Assume independent Gaussian columns, $|\vartheta_j|\le B$, at least one
nonnull, fixed $0<q\le1/2$, the default $\delta$ and zero numerical margins.
Suppose $\nu/H^{3/2}\to a\in[0,\infty)$.
\begin{enumerate}\smallitems
\item For $a<a_\infty$, both releases have power tending to zero for
\emph{any} subdivision after the first cell and any prespecified
$\gamma_m\in[1/H,1]$. With $K$ fixed log intervals this holds for
$a<a_K$.
\item Now impose the dense local assumptions of Theorem~\ref{thm:upper},
with $P_1(\{|\vartheta|>B-\epsilon\})>0$ for every $\epsilon>0$.
For fixed $K$, $a>a_K$ and fixed pilot $0<\gamma<1$, put
$b=\sqrt2/(Ka)$ and $f=F(s_b)$. The limiting powers satisfy
\[
 \pow_{\rm U}\longrightarrow A(s_b)\min(1,f/r_\gamma),\qquad
 \pow_{\rm D}\longrightarrow
 \begin{cases}
 A(s_b),&f>r_\gamma,\\
 0,&f<r_\gamma .
 \end{cases}
\]
\item For $a>a_\infty$ under the same dense hypotheses and fixed pilot,
both releases attain limiting power $A(r_\gamma)$ for any prespecified subdivisions
whose largest width in $\log(m/v)/\log(100mH)$ vanishes after the first cell.
\end{enumerate}
\end{theorem}

For the default grid $d_{63}=31/189$ since $4/9=28/63$ maximizes
$x-x^{3/2}$ on $[0,1]$. The unlimited-resolution threshold is positive.
The joint bound in Theorem~\ref{thm:upper} avoids it. These are thresholds
of specific procedures. They impose no minimum horizon on all FDR methods.

\hd{A second threshold.} By strict increase of $F$, deterministic activity
above $a_K$ requires $s_b>\gamma r_\gamma$ away from equality. There is
a unique $b_{\rm D}\in(0,B)$ satisfying
\[
                 F_{b_{\rm D}}(\gamma^2 r_\gamma)=\gamma r_\gamma.
\]
The left side decreases strictly from a larger value by strict concavity
at $b=0$ to at most $q\gamma^2 r_\gamma$ at $b=B$. Thus the deterministic
threshold is $\max\{a_K,\sqrt2/(Kb_{\rm D})\}$. Randomization can give
positive power throughout an interval where the deterministic release
has none. Appendix~\ref{app:lower} treats the strict regimes.

\subpage{Numerical witnesses and a persistent market factor}
\setlength{\parskip}{4pt}

\hd{A separation between releases.}
Consider the independent dense model with 10\% nonnulls of absolute
standardized shift $B=2.5$, $q=.05$ and $\gamma=.70$. For the
unrounded box procedure, interval arithmetic gives
\[
  .08380<a_\infty<.08381,\qquad .09278<a_{63}<.09279,\qquad
  .17619<\frac{\sqrt2}{63b_{\rm D}}<.17620 .
\]
For example, if $\nu/H^{3/2}\to.12$, the 63-interval deterministic
power tends to zero. Randomized power tends to a number strictly between
$.15667$ and $.15668$. The discrepancy arises at the last step. There
are too few offers to support the required rank, but their charges
still allow random inclusion. These constants describe asymptotic
sequences, without a finite-panel recommendation to randomize.
\label{sec:strong}

Implementation margins matter in an asymptotic comparison. The numerical
rule decreases each $T_j^-$ by $10^{-8}$, increases each $T_j^+$ by
$10^{-8}$, and subtracts $10^{-9}$ from $L_0$. These changes are conservative
in exact arithmetic. Appendix~\ref{app:profiles} gives strict witnesses with
these fixed margins. Under the model, default budget, branch and horizon assumptions of
Theorem~\ref{thm:upper}, with 10\% nonnulls all having
absolute shift $\vartheta$ and $\gamma=.70$, they imply the following
limiting brackets. The last column divides by known-scale BH power, since
BY power vanishes in this model.

\tbl{Certified asymptotic power brackets for local signals}\label{tab:witness}
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$q$&$|\vartheta|$&RCR, pilot .70&Known-scale BH&Fraction recovered\\
\midrule
.01&2.5&[.060957, .060959]&[.070409, .070411]&[.8657, .8658]\\
.01&3.0&[.242327, .242329]&[.256885, .256887]&[.9433, .9434]\\
.05&2.5&[.209762, .209764]&[.230467, .230469]&[.9101, .9102]\\
.05&3.0&[.478192, .478194]&[.495052, .495054]&[.9659, .9660]\\
\bottomrule
\end{tabular}
\end{center}
\minor{Each bracket bounds the lower and upper limits of expected power or
the indicated ratio. These are population calculations. Finite-panel
performance is studied separately.}

\begin{proposition}[An unobserved common factor]\label{prop:factor}
Take independent standard normals $F_t,\epsilon_{tj}$ and
\[
 X_{tj}/\sigma_j=\vartheta_j/\sqrt n+F_t/2+(\sqrt3/2)\epsilon_{tj}.
\]
A fraction tending to $1/4$ of the standardized shifts equal $4$ and the rest
are zero. At $q=.05$, $\gamma=.70$, if $\nu/H^{3/2}\to\infty$, the 64-cell
box rule with the default $\delta$ and the stated fixed margins has
a lower limit of expected power
at least $0.325$. BY power tends to zero.
\end{proposition}

The pairwise correlation in this example remains $1/4$ at every dimension.
The proof in Appendix~\ref{app:dense} uses only a subset of market states,
so the bound need not approximate the actual power. It concerns the box
option, which can always be specified in advance.

\secpage{Paired return-panel experiments}\label{sec:simulation}

We asked how much power the procedure retains on a fixed, diverse grid
and how it compares with procedures that substitute fitted correlations
in a Gaussian conditional law. We used 172,032 primary and stress panels.
A separate experiment adds 36,864 regression panels. Every panel is tested
at both $q=.01$ and $q=.05$ by every method. We fixed the original design
locally after small development runs, without public preregistration.
The regression extension, known-scale comparison and extra historical
diagnostics are supplementary.

\hd{Panel dimensions and effects.}
Cross $m\in\{100,500,2000\}$ with $T\in\{60,120,240,600\}$. Draw
independent annual volatilities log-uniformly between 6\% and 28\%.
Divide them by $\sqrt{12}$ to obtain monthly scales. In nonnull panels
choose a uniform subset of $m/10$ strategies. Randomly permute the list
$.20,.35,.50,.65$ of annualized absolute Sharpe ratios and cycle through
it to assign signals in random order with independent fair signs. Add
the signed ratio divided by $\sqrt{12}$ to standardized monthly noise,
then multiply by each monthly scale. All other means are zero.

\hd{Dependence.}
In addition to independent standard normal noise, generate each month's
standardized errors as
\[
 \epsilon_{tj}=\sqrt a M_t+\sqrt{b/3}\sum_{\ell=1}^3 L_{\ell j}W_{t\ell}
          +\sqrt c\,G_{t,g(j)}+\sqrt{1-a-b-c}\,U_{tj}.
\]
All shocks are independent standard normals. The three style loadings
$L_{\ell j}$ are independent fair signs fixed across time within a panel,
and $g$ assigns labels cyclically to ten sectors. Mixed panels have
$(a,b,c)=(.20,.15,.25)$ and sector panels have $(.10,.05,.75)$.
Off-diagonal correlations are at least $a-b=.05$ in these 24 power cells
and zero in the 12 independent cells. We average the 36 cells equally.
Each has 2,048 draws. The 12 mixed all-null cells have 4,096 draws each.
All cells use independent streams.

\hd{Departures from the model.}
Two further designs, each with 2,048 draws per cell and signals, multiply
the mixed noise by a common monthly scale. In the first it is
$\sqrt{3/\chi^2_5}$ with independent monthly draws. In the second it is
$\sqrt{h_t}$ with $h_{t+1}=.06+h_t(.82+.12M_t^2)$, starting at one with
256 burn-in steps. The latter recursion uses the same market shock as
the returns. These stress tests have no asserted exact FDR guarantee.

\hd{Testing and scoring.}
The testing function receives the observed panel, fixed settings and
independent auxiliary uniforms. Only a separate scoring function uses
truth. All tests are two-sided. RCR-D uses pilot $.70$ and deterministic
release. RCR-U uses pilot $.90$ and a common uniform. We include both
crossed choices to isolate the effect of randomization. The first cell
plus 63 log intervals and $\delta=1/2000$ apply throughout. The dimension
switch \eqref{eq:switch} uses the box for every study panel. For RCR-U
and the randomized BY comparator, primary simulation summaries integrate
the release over the common uniform given the panel. We also store a realized
count and false count. Fitted dBH uses realized independent label uniforms,
reused across levels within a panel. Appendix~\ref{app:comparisons} gives
the comparator specifications.

\subpage{Power, false discoveries and computation}\label{sec:bench}

\tbl{Paired Gaussian performance, stress maxima and method times}\label{tab:bench}
\begin{center}\small
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}llrrrrrrrr@{}}
\toprule
$q$&Method&Power&SE&FDR&Max G&Max S&Gap B&Gap Z&ms\\
\midrule
.01 & BH & 10.73 & 0.020 & 0.76 & 1.32 & 1.04 & 100.0 & 94.4 & 0.142 \\
 & BY & 6.80 & 0.017 & 0.12 & 0.24 & 0.29 & 0.0 & 0.0 & 0.120 \\
 & Bonferroni & 6.61 & 0.016 & 0.37 & 1.20 & 0.95 & -4.6 & -4.3 & 0.005 \\
 & $|t|\ge3$ & 20.16 & 0.024 & 14.57 & 84.55 & 36.11 & 340.0 & 320.9 & 0.007 \\
 & e-BH & 4.06 & 0.016 & 0.01 & 0.06 & 0.15 & -69.6 & -65.7 & 0.162 \\
 & Anchored BY & 6.80 & 0.017 & 0.12 & 0.24 & 0.29 & 0.0 & 0.0 & 0.218 \\
 & RU-BY & 9.09 & 0.017 & 0.69 & 1.17 & 0.94 & 58.3 & 55.0 & 0.344 \\
 & Fitted dBH & 10.71 & 0.020 & 0.79 & 1.37 & 1.02 & 99.6 & 94.0 & 2.822 \\
 & Fitted LR & 8.82 & 0.019 & 0.50 & 1.15 & 0.94 & 51.6 & 48.7 & 2.889 \\
\addlinespace[2pt]
 & \lead{RCR-D} & 10.44 & 0.020 & 0.69 & 1.20 & 0.89 & 92.7 & 87.4 & 8.999 \\
 & \lead{RCR-U} & 10.54 & 0.020 & 0.72 & 1.28 & 0.96 & 95.3 & 89.9 & 9.427 \\
\midrule
.05 & BH & 16.11 & 0.025 & 3.75 & 4.71 & 4.61 & 100.0 & 95.5 & 0.107 \\
 & BY & 10.06 & 0.020 & 0.58 & 1.10 & 0.95 & 0.0 & 0.0 & 0.109 \\
 & Bonferroni & 9.58 & 0.019 & 1.57 & 4.17 & 3.88 & -7.9 & -7.5 & 0.005 \\
 & $|t|\ge3$ & 20.16 & 0.024 & 14.57 & 84.55 & 36.11 & 166.9 & 159.4 & 0.008 \\
 & e-BH & 7.96 & 0.019 & 0.16 & 0.35 & 0.39 & -34.6 & -33.1 & 0.149 \\
 & Anchored BY & 10.06 & 0.020 & 0.58 & 1.10 & 0.95 & 0.0 & 0.0 & 0.221 \\
 & RU-BY & 13.74 & 0.020 & 3.27 & 4.84 & 4.16 & 60.8 & 58.1 & 0.393 \\
 & Fitted dBH & 16.07 & 0.025 & 3.94 & 4.86 & 4.86 & 99.3 & 94.8 & 4.627 \\
 & Fitted LR & 13.64 & 0.022 & 2.43 & 4.27 & 4.13 & 59.2 & 56.5 & 3.644 \\
\addlinespace[2pt]
 & \lead{RCR-D} & 15.52 & 0.024 & 3.32 & 4.32 & 4.25 & 90.2 & 86.2 & 16.743 \\
 & \lead{RCR-U} & 15.76 & 0.025 & 3.56 & 4.59 & 4.56 & 94.1 & 89.9 & 18.340 \\
\bottomrule
\end{tabular}
\end{center}
\minor{Except for $q$ and time, entries are percentages. SE is Monte Carlo
standard error of power in percentage points. Mean power, FDR, gap ratios
and elapsed milliseconds are from the 36 primary cells. Max G is the
largest observed FDR over all 48 Gaussian cells including the global null.
Max S covers 24 stress cells. The two additional pilot combinations appear
in the archive. The fixed screen motivated by
Harvey, Liu and Zhu \cite{HLZ} is independent of $q$.}

\hd{Two power references.}
Let $P_D$ denote pooled power for method $D$. Gap B is
$(P_D-P_{\BY})/(P_{\BH}-P_{\BY})$. Among all sets between BY and BH, the
infeasible support oracle adds to BY every true signal in BH and no false
one. It maximizes the true count and cannot raise the realized BY false
fraction. Its power equals BH power. The ratio measures recovery within
this restricted comparison. Other procedures can lie outside $[0,1]$.

Gap Z substitutes known-scale Gaussian BH power for $P_{\BH}$. We integrate
that reference distribution separately using 8,192 new standardized
Gaussian score draws per dependence design and dimension, with shifts
equal to signed annual Sharpe times $\sqrt{T/12}$. The four horizons
share noise and signal assignments only in this independent integration.
No population parameter enters a paired test. This reference has no general
optimality or finite-sample FDR claim under dependence.

\panel{At $q=.05$, RCR-D recovered 90.2\% and RCR-U 94.1\% of the
Student BH gain over BY. Against the known-scale reference these figures
were 86.2\% and 89.9\%. Fitted dBH had higher power than either and took
less time. Its fitted conditional law is outside our guarantee.}

\subpage{Why the length of the history still matters}\label{sec:time}

Recovery percentages can look high when very few signals are discoverable.
At 60 months and $q=.05$, the best of the two prespecified RCR releases
found less than one signal in 200 on average. At 600 months the two
found almost half. The gain over BY was 0.35 percentage points for RCR-U at 60 months
and 13.89 points at 600 months.

\tbl{Power by training history and the gain over BY}\label{tab:horizon}
\begin{center}\small
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$q$&$T$&BY&RCR-D&RCR-U&BH&Known&Gain&SE&Gap Z\\
\midrule
.01 & 60 & 0.028 & 0.125 & 0.127 & 0.131 & 0.160 & 0.099 & 0.007 & 75.1 \\
 & 120 & 0.191 & 0.605 & 0.620 & 0.639 & 0.741 & 0.429 & 0.013 & 78.0 \\
 & 240 & 1.667 & 4.373 & 4.540 & 4.755 & 5.173 & 2.873 & 0.032 & 81.9 \\
 & 600 & 25.294 & 36.645 & 36.868 & 37.377 & 37.766 & 11.574 & 0.051 & 92.8 \\
\midrule
.05 & 60 & 0.115 & 0.438 & 0.465 & 0.500 & 0.602 & 0.351 & 0.013 & 72.0 \\
 & 120 & 0.563 & 1.868 & 1.966 & 2.086 & 2.333 & 1.404 & 0.025 & 79.3 \\
 & 240 & 4.131 & 10.772 & 11.273 & 11.964 & 12.544 & 7.142 & 0.049 & 84.9 \\
 & 600 & 35.429 & 49.003 & 49.319 & 49.900 & 50.112 & 13.890 & 0.054 & 94.6 \\
\bottomrule
\end{tabular}
\end{center}
\minor{Power and Gap Z in percent. Each row pools nine cells. Known is
Gaussian BH with known scales. Gain and SE refer to RCR-U minus BY,
in percentage points, paired by panel. Gap Z here refers to RCR-U.}

\fig{Detection probability by absolute annual Sharpe at $q=.05$}\label{fig:sharpe}
\begin{center}
\setlength{\unitlength}{1bp}\sffamily\footnotesize\color{grey}
\begin{picture}(456,122)
\put(38.000,113.000){\makebox(0,0)[l]{\bfseries 240 months}}
\put(38.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(38.000,6.000){\makebox(0,0)[c]{0\%}}
\put(80.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(80.000,6.000){\makebox(0,0)[c]{25\%}}
\put(122.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(122.000,6.000){\makebox(0,0)[c]{50\%}}
\put(164.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(164.000,6.000){\makebox(0,0)[c]{75\%}}
\put(206.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(206.000,6.000){\makebox(0,0)[c]{100\%}}
\put(29.000,94.000){\makebox(0,0)[r]{0.20}}
\put(38.000,90.000){\color{baseblue}\rule{0.242bp}{8.000bp}}
\put(38.242,90.000){\color{teal}\rule{0.902bp}{8.000bp}}
\put(38.788,88.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(43.388,94.000){\makebox(0,0)[l]{0.68\%}}
\put(29.000,72.000){\makebox(0,0)[r]{0.35}}
\put(38.000,68.000){\color{baseblue}\rule{1.331bp}{8.000bp}}
\put(39.331,68.000){\color{teal}\rule{4.272bp}{8.000bp}}
\put(43.892,66.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(48.492,72.000){\makebox(0,0)[l]{3.33\%}}
\put(29.000,50.000){\makebox(0,0)[r]{0.50}}
\put(38.000,46.000){\color{baseblue}\rule{6.113bp}{8.000bp}}
\put(44.113,46.000){\color{teal}\rule{12.872bp}{8.000bp}}
\put(58.875,44.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(63.475,50.000){\makebox(0,0)[l]{11.30\%}}
\put(29.000,28.000){\makebox(0,0)[r]{0.65}}
\put(38.000,24.000){\color{baseblue}\rule{20.050bp}{8.000bp}}
\put(58.050,24.000){\color{teal}\rule{26.506bp}{8.000bp}}
\put(88.352,22.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(92.952,28.000){\makebox(0,0)[l]{27.71\%}}
\put(261.000,113.000){\makebox(0,0)[l]{\bfseries 600 months}}
\put(261.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(261.000,6.000){\makebox(0,0)[c]{0\%}}
\put(303.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(303.000,6.000){\makebox(0,0)[c]{25\%}}
\put(345.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(345.000,6.000){\makebox(0,0)[c]{50\%}}
\put(387.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(387.000,6.000){\makebox(0,0)[c]{75\%}}
\put(429.000,15.000){\color{rulegrey}\rule{0.450bp}{86.000bp}}
\put(429.000,6.000){\makebox(0,0)[c]{100\%}}
\put(261.000,90.000){\color{baseblue}\rule{2.238bp}{8.000bp}}
\put(263.238,90.000){\color{teal}\rule{6.580bp}{8.000bp}}
\put(269.913,88.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(274.513,94.000){\makebox(0,0)[l]{5.25\%}}
\put(261.000,68.000){\color{baseblue}\rule{20.840bp}{8.000bp}}
\put(281.840,68.000){\color{teal}\rule{26.983bp}{8.000bp}}
\put(310.491,66.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(315.091,72.000){\makebox(0,0)[l]{28.47\%}}
\put(261.000,46.000){\color{baseblue}\rule{76.662bp}{8.000bp}}
\put(337.662,46.000){\color{teal}\rule{38.501bp}{8.000bp}}
\put(377.801,44.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(382.401,50.000){\makebox(0,0)[l]{68.55\%}}
\put(261.000,24.000){\color{baseblue}\rule{138.237bp}{8.000bp}}
\put(399.237,24.000){\color{teal}\rule{19.269bp}{8.000bp}}
\put(418.747,22.000){\color{rust}\rule{1.200bp}{12.000bp}}
\put(423.347,28.000){\makebox(0,0)[l]{93.75\%}}
\end{picture}\\[3pt]
{\color{baseblue}\rule{12pt}{7pt}} BY\qquad
{\color{teal}\rule{12pt}{7pt}} Additional RCR-D power\qquad
{\color{rust}\rule{1.4pt}{8pt}} BH
\end{center}
\minor{The labels give total RCR-D power. The two panels use the same
horizontal scale. Each bar averages the within-signal-group power over
the nine Gaussian cells for that horizon.}

At 600 months and absolute Sharpe $.20$, RCR-D found only 5.25\% of
signals. At Sharpe $.50$, power rose to 68.55\% against 45.63\% for BY.
A larger share of the strongest effects was already detectable by BY.
This dependence on signal strength limits what any average can convey.

\hd{Dependence and size.}
At 5\%, RCR-D recovered 90.1\%, 90.0\% and 90.6\% of the studentized
BH gain over BY in independent, mixed and sector panels, respectively.
The corresponding recoveries across $m=100,500,2000$ were 91.1\%,
89.6\% and 90.0\%. These designs hold the signal fraction constant.
They do not predict performance with a handful of rare alphas.

\subpage{What changes with the pilot and the release?}

\tbl{Paired changes in power and FDR, in percentage points}\label{tab:difference}
\begin{center}\small
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
&&\multicolumn{3}{c}{$q=.01$}&\multicolumn{3}{c}{$q=.05$}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
First&Second&Power&SE&FDR&Power&SE&FDR\\
\midrule
\lead{RCR-D} & BY & 3.642 & 0.015 & 0.564 & 5.461 & 0.019 & 2.741 \\
\lead{RCR-D} & RU-BY & 1.352 & 0.009 & -0.001 & 1.780 & 0.011 & 0.057 \\
\lead{RCR-D} & Fitted LR & 1.615 & 0.011 & 0.189 & 1.877 & 0.012 & 0.893 \\
\lead{RCR-D} & Fitted dBH & -0.274 & 0.005 & -0.107 & -0.550 & 0.007 & -0.612 \\
\midrule
RCR-U (.70) & \lead{RCR-D} & 0.006 & 0.001 & 0.007 & 0.016 & 0.001 & 0.036 \\
RCR-D (.90) & \lead{RCR-D} & 0.065 & 0.004 & 0.026 & 0.084 & 0.007 & 0.107 \\
\lead{RCR-U} & RCR-D (.90) & 0.037 & 0.003 & 0.010 & 0.151 & 0.005 & 0.128 \\
\lead{RCR-U} & Fitted dBH & -0.172 & 0.004 & -0.071 & -0.315 & 0.005 & -0.377 \\
\bottomrule
\end{tabular}
\end{center}
\minor{Differences are first minus second over the same 36 Gaussian
cells. SE applies to the power difference. Parentheses mark a pilot
different from that release's default. LR denotes Lee--Ren e-BH-CC.}

Randomization with pilot $.70$ contributed little to mean power.
At $.90$ its average contribution was larger, especially at 5\%.
The matched-pilot comparisons obey the inclusion in
Theorem~\ref{thm:finite}. Cross-pilot comparisons need not do so.
RCR-D gained 1.78 points over randomized BY at $q=.05$, with a mean
FDR difference of 0.057 points. Anchored BY and BY had the same
rounded pooled power. The archive gives the results before rounding.

\hd{Error rates.}
In the Gaussian global null with $m=2000$ and $T=120$ at $q=.01$,
RCR-U attained its largest observed Gaussian FDR of 1.276\% (SE 0.175
points). Fitted dBH reached 1.367\% (SE 0.181 points) there.
These are selected maxima. The family of simulation uncertainty intervals
in Appendix~\ref{app:repro} is compatible with 1\% at both peaks.
The simulations alone do not establish failure of either fitted rule.
Section~\ref{sec:adverse} gives separate finite-sample calculations. The fixed $|t|\ge3$ screen rejected on
84.55\% of global-null panels at $m=2000,T=60$.

Under Student and GARCH stresses, RCR-U's mean powers at 5\% were
15.98\% and 16.36\%. Its largest stress FDR was 4.56\%.
An independent scale for each month breaks the orbit used in the proof.
These runs cannot justify using the exact bound in that setting.

\hd{Cost.}
Times are per panel and level on an Intel N100, with three workers and
one numerical library thread per worker. Shared score preparation
averaged 4.29 ms and is excluded from method times, as are compilation
and scoring. Correlation rows are included. Randomized timings include
the underlying deterministic fit, and cached critical values and fixed
method order can affect these measurements. RCR-D averaged 0.37, 3.30
and 46.56 ms at 5\% over the three dimensions, in increasing order.
The ratios in Table~\ref{tab:bench} concern statistical power alone.

\subpage{A separate regression experiment with negative correlations}\label{sec:negative}

The first factor designs cannot test how negative residual correlations
affect calibration. We added a five-control experiment with a covariance
pattern whose negative correlations cannot all be removed by changing
the signs of the test statistics. The design crosses the same twelve
dimension and history pairs, with 1,024 nonzero-signal panels and 2,048
global-null panels per pair. It uses new random streams and the original
methods and tuning.

The first five columns are observed controls with independent normal
returns of monthly mean $.04/12$ and standard deviation $.16/\sqrt{12}$.
Their regression coefficients are independent uniform draws on
$[-.5,.5]$ fixed within a panel. For the remaining $m$ columns set
intercepts using the same signal design, with Sharpe defined relative
to residual volatility. Form standardized residuals as
\[
 \epsilon_{tj}=\sqrt{.60}\,\langle w_j,Z_t\rangle+
                    \sqrt{.15}\,G_{t,g(j)}+.5\,U_{tj},
\]
with $Z_t$ a two-dimensional standard normal, independent of the controls,
sectors and idiosyncratic shocks. The unit vectors $w_j$ repeat cyclically
at angles $0,2\pi/3,4\pi/3$. Three successive strategies in different
sectors have pairwise correlation $-.30$. The product of the three
correlations is negative and invariant to sign reversals. The testing
code receives the control positions, estimates slopes from the returns
and uses $\nu=T-6$. It never receives the simulated slopes or exposures.

\tbl{Five-control regression with signed residual dependence}\label{tab:signed}
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
&\multicolumn{4}{c}{$q=.01$}&\multicolumn{4}{c}{$q=.05$}\\
\cmidrule(lr){2-5}\cmidrule(l){6-9}
Method&Power&FDR&Max&Gap B&Power&FDR&Max&Gap B\\
\midrule
BH & 10.20 & 0.69 & 1.03 & 100.0 & 15.40 & 3.06 & 4.01 & 100.0 \\
BY & 6.31 & 0.14 & 0.43 & 0.0 & 9.56 & 0.55 & 0.95 & 0.0 \\
Bonferroni & 6.18 & 0.27 & 0.90 & -3.4 & 8.99 & 0.85 & 3.12 & -9.7 \\
$|t|\ge3$ & 19.30 & 8.59 & 52.34 & 333.8 & 19.30 & 8.59 & 52.34 & 166.7 \\
e-BH & 3.57 & 0.00 & 0.05 & -70.3 & 7.48 & 0.20 & 0.49 & -35.6 \\
Anchored BY & 6.31 & 0.14 & 0.43 & 0.0 & 9.56 & 0.55 & 0.95 & 0.0 \\
RU-BY & 8.60 & 0.60 & 1.00 & 58.8 & 13.11 & 2.52 & 4.00 & 60.7 \\
Fitted dBH & 10.27 & 0.76 & 1.07 & 101.8 & 15.52 & 3.41 & 4.32 & 102.1 \\
Fitted LR & 7.92 & 0.40 & 0.90 & 41.4 & 13.15 & 1.75 & 3.42 & 61.5 \\
\midrule
\lead{RCR-D} & 9.90 & 0.61 & 0.97 & 92.4 & 14.87 & 2.69 & 3.60 & 90.9 \\
\lead{RCR-U} & 10.01 & 0.66 & 0.99 & 95.2 & 15.09 & 2.91 & 3.75 & 94.7 \\
\bottomrule
\end{tabular}
\end{center}
\minor{All entries are percentages. Power, mean FDR and Gap B use
the twelve nonzero-signal cells. Max is the largest empirical FDR
over all 24 cells at the indicated level. This study is supplementary.}

At $q=.05$, the RCR-U power gain over BY was 5.53 percentage
points (paired SE 0.051). It trailed fitted dBH by 0.43 points (SE
0.014). Fitted dBH can select outside BH and here slightly exceeded
its power. RCR-U recovered 94.7\% of the BY-to-BH difference (SE 0.21
points). Its peak FDR was 3.75\% (SE 0.39 points). A negative
correlation triangle is compatible with competitive BH performance.

\subpage{What a favorable benchmark can miss}\label{sec:adverse}

The Gaussian maxima of 4.71\% for BH and 4.86\% for fitted dBH at
$q=.05$ both occurred in the same all-null cell ($m=100$, $T=120$),
with Monte Carlo standard errors of 0.33 and 0.34 percentage points.
The maxima restricted to the 36 power cells were 4.59\% and 4.65\%.
Neither the choice of correlations nor these estimates settles uniform
control. Two supplementary calculations isolate different failures.
They use the exact mathematical procedures of Appendix~\ref{app:comparisons}
and do not enter any simulation average.

\begin{proposition}[Positive correlations and a single signal]\label{prop:bh}
Take $m=500$, $T=600$. In units of each column's monthly standard deviation,
generate independent months with
\[
 X_{tj}=b F_t+\sqrt{1-b^2}\,U_{tj}\quad(j<m),\qquad
 X_{tm}=F_t+\frac{.65}{\sqrt{12}},\qquad b=\frac9{40},
\]
where the factor and all idiosyncratic shocks are independent standard
normals. For two-sided one-sample Student p-values, ordinary BH has
$\FDR>1.0005q$ at both $q=.01$ and $q=.05$.
\end{proposition}

At the 5\% target the BH lower bound is 5.0025\%. In the same model
Theorem~\ref{thm:finite} bounds the FDR of both RCR releases by
$(499/500)\,5\%=4.99\%$. At the 1\% target the corresponding lower
and upper bounds are 1.0005\% and 0.998\%.

The determinant of the correlation matrix is $(1-b^2)^{499}>0$ by
triangular factorization, and its smallest off-diagonal entry is
$b^2=.050625$. Thus the correlation floor in the mixed and sector designs
is compatible with a violation. The one nonzero mean has annualized
Sharpe .65, already in the simulation grid. Its return reveals the common
shock up to a shift. This construction adapts the shared factor in
Meng's Gaussian score examples \cite{Meng}. Here every column uses
its own sample variance. Appendix~\ref{app:student} conditions on both
the mean and residual length of the factor.

\begin{proposition}[Estimating a zero correlation]\label{prop:plugin}
Let $X_{tj}\sim N(0,\sigma_j^2)$ independently across months and columns
$j=1,2$, with fixed $\sigma_j>0$. Transform the Student statistics
to signed normal scores and fit their line with the same panel's Pearson
correlation. At $q=.05$, the FDRs strictly exceed the following percentages.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
Months&Fitted dBH&Fitted Lee--Ren\\
\midrule
10&5.00298\%&5.01289\%\\
11&5.00136\%&5.00448\%\\
\bottomrule
\end{tabular}
\end{center}
Appendix~\ref{app:plugin} proves the bounds. The marginal normal scores
are exact and independent of the estimated correlation. Substituting
that estimate still changes the conditional law used for calibration.
Here BH has FDR $q$ and both RCR releases revert to BY with FDR $q/H_2$,
by independence and \eqref{eq:restore}.

\panel{These are lower bounds. They establish failures of uniform
control even though the certified excesses are small. The two-null
calculation concerns short histories. It gives no evidence of excess
FDR for the fitted rules at the 60--600 month horizons in our grid.}

\secpage{US long--short factor portfolios}\label{sec:history}

We use all 153 US monthly capped value-weighted spreads in the public
Jensen--Kelly--Pedersen release \cite{JKP}, complete from January 1976
through December 2025. We use the decimal return column as supplied.
A fixed change of orientation leaves two-sided decisions unchanged.
For the mean exercise we test all 153. For the intercept exercise we hold
out five observed characteristic spreads as controls and test the other 148.
The controls concern size (\texttt{market\_equity}), book-to-market
(\texttt{be\_me}), momentum (\texttt{ret\_12\_1}), operating profitability
(\texttt{ope\_be}) and investment (\texttt{at\_gr1}). The original controls omit the broad market excess return.
Section~\ref{sec:market} examines how that choice affects the lists.

\tbl{Full-sample discoveries and a ten-year holdout}\label{tab:history}
\begin{center}\small
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
&\multicolumn{2}{c}{Full means}&\multicolumn{2}{c}{Full alpha}&
 \multicolumn{3}{c}{Holdout means}&\multicolumn{3}{c}{Holdout alpha}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-8}\cmidrule(l){9-11}
Method&1\%&5\%&1\%&5\%&$R$&Pos.&SR&$R$&Pos.&SR\\
\midrule
BH & 55 & 67 & 71 & 94 & 69 & 56 & 0.585 & 99 & 77 & 0.868 \\
BY & 35 & 55 & 53 & 69 & 53 & 44 & 0.627 & 75 & 60 & 0.887 \\
Bonferroni & 22 & 32 & 38 & 48 & 35 & 26 & 0.682 & 52 & 41 & 1.123 \\
$|t|\ge3$ & 52 & 52 & 61 & 61 & 52 & 43 & 0.620 & 74 & 59 & 0.894 \\
e-BH & 28 & 51 & 46 & 61 & 50 & 41 & 0.625 & 74 & 59 & 0.894 \\
Anchored BY & 35 & 55 & 53 & 76 & 53 & 44 & 0.627 & 84 & 65 & 0.855 \\
RU-BY & 44 & 59 & 59 & 77 & 53 & 44 & 0.627 & 76 & 60 & 0.893 \\
Fitted dBH & 55 & 67 & 71 & 94 & 69 & 56 & 0.585 & 99 & 77 & 0.868 \\
Fitted LR & 51 & 64 & 62 & 89 & 64 & 53 & 0.613 & 96 & 74 & 0.854 \\
\midrule
\lead{RCR-D} & 55 & 67 & 69 & 94 & 69 & 56 & 0.585 & 99 & 77 & 0.868 \\
\lead{RCR-U} & 55 & 67 & 69 & 94 & 69 & 56 & 0.585 & 99 & 77 & 0.868 \\
\bottomrule
\end{tabular}
\end{center}
\minor{Full uses all 600 months. Holdout columns use $q=.05$.
$R$ counts discoveries trained on January 1976--December 2015 only.
Pos.\ counts positive training-oriented average returns during 2016--2025.
SR is the annualized Sharpe of the equal-weight portfolio in those 120
months. Randomized methods use a single recorded draw in each analysis.}

\hd{What counts as a subsequent gain?}
Let $\widehat\mu_j,\widehat\Gamma_j$ be training estimates. For each selected
spread compute the monthly return
\[
 Y_{tj}=\operatorname{sign}(\widehat\mu_j)
             (R_{tj}-F_t^\top\widehat\Gamma_j)
\]
in the test period. For raw means omit the hedge. We keep the training
intercept in the return by subtracting only the fitted factor exposure.
We count positive test-period averages and compute $\sqrt{12}\,\bar Y/s_Y$
with the sample standard deviation of monthly portfolio returns. All
quantities used to form positions are frozen before evaluation.

In the five-control holdout, BH, fitted dBH and both RCR releases chose
the same 99 names. BY chose 75. Of the 24 additions, 17 were positive,
with an additions-only portfolio Sharpe of 0.600. The combined portfolio
Sharpe fell from 0.887 to 0.868. At $q=.01$, RCR-D added 13 to BY's 62,
with 12 positive. The corresponding Sharpe fell from 0.974 to 0.887.
These results illustrate the difference between finding signals and
constructing an efficient portfolio.

\subpage{Rolling evaluation}

Each December we train on the most recent $T$ months and evaluate the
following twelve. Training overlaps, while test months are disjoint within
each horizon. There are 45, 40 and 30 windows for $T=60,120,240$, respectively.
A portfolio earns zero in empty years. The same strategy can be counted
in several windows. Separate FDR statements for the training analyses
provide no FDR bound for their union.

\tbl{Rolling five-control intercepts at $q=.05$}\label{tab:roll}
\begin{center}\small
\setlength{\tabcolsep}{5.2pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
&\multicolumn{3}{c}{60 months}&\multicolumn{3}{c}{120 months}
 &\multicolumn{3}{c}{240 months}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}\cmidrule(l){8-10}
Method&$\bar R$&SR&SR$_c$&$\bar R$&SR&SR$_c$&$\bar R$&SR&SR$_c$\\
\midrule
BH & 12.3 & 0.95 & 0.82 & 31.0 & 0.88 & 0.75 & 64.9 & 1.10 & 1.10 \\
BY & 4.6 & 0.75 & 0.72 & 17.7 & 0.95 & 0.79 & 43.8 & 0.98 & 0.98 \\
Bonferroni & 3.2 & 0.79 & 0.67 & 11.4 & 0.85 & 0.77 & 29.6 & 0.99 & 0.99 \\
$|t|\ge3$ & 11.1 & 0.91 & 0.74 & 22.8 & 0.89 & 0.82 & 45.3 & 1.11 & 1.11 \\
e-BH & 2.2 & 0.53 & 0.47 & 14.3 & 1.03 & 0.91 & 39.2 & 0.83 & 0.83 \\
Anchored BY & 4.6 & 0.75 & 0.72 & 18.1 & 0.94 & 0.78 & 46.9 & 1.00 & 1.00 \\
RU-BY & 8.1 & 0.83 & 0.75 & 25.6 & 0.97 & 0.88 & 51.6 & 0.97 & 0.97 \\
Fitted dBH & 12.2 & 0.92 & 0.82 & 31.1 & 0.90 & 0.77 & 64.8 & 1.10 & 1.10 \\
Fitted LR & 7.0 & 0.80 & 0.69 & 25.9 & 0.82 & 0.69 & 57.5 & 0.97 & 0.97 \\
\midrule
\lead{RCR-D} & 10.0 & 0.90 & 0.81 & 29.9 & 0.91 & 0.79 & 62.8 & 1.07 & 1.07 \\
\lead{RCR-U} & 10.5 & 0.85 & 0.80 & 30.4 & 0.90 & 0.78 & 63.8 & 1.09 & 1.09 \\
\bottomrule
\end{tabular}
\end{center}
\minor{Mean discoveries and Sharpe use every available evaluation year,
starting in 1981, 1986 and 1996. SR$_c$ restricts all three to the
common January 1996--December 2025 calendar in a supplementary analysis.}

\fig{Discoveries by evaluation year with ten years of training}\label{fig:path}
\begin{center}
\setlength{\unitlength}{1bp}\sffamily\footnotesize\color{grey}
\begin{picture}(456,134)
\put(27.000,19.000){\color{rulegrey}\rule{421.000bp}{0.450bp}}
\put(20.000,19.000){\makebox(0,0)[r]{0}}
\put(27.000,40.600){\color{rulegrey}\rule{421.000bp}{0.450bp}}
\put(20.000,40.600){\makebox(0,0)[r]{20}}
\put(27.000,62.200){\color{rulegrey}\rule{421.000bp}{0.450bp}}
\put(20.000,62.200){\makebox(0,0)[r]{40}}
\put(27.000,83.800){\color{rulegrey}\rule{421.000bp}{0.450bp}}
\put(20.000,83.800){\makebox(0,0)[r]{60}}
\put(27.000,105.400){\color{rulegrey}\rule{421.000bp}{0.450bp}}
\put(20.000,105.400){\makebox(0,0)[r]{80}}
\put(27.000,127.000){\color{rulegrey}\rule{421.000bp}{0.450bp}}
\put(20.000,127.000){\makebox(0,0)[r]{100}}
\put(28.000,19.000){\color{baseblue}\rule{7.300bp}{3.240bp}}
\put(28.000,22.240){\color{teal}\rule{7.300bp}{5.400bp}}
\put(27.800,28.270){\color{rust}\rule{7.700bp}{1.150bp}}
\put(31.650,8.000){\makebox(0,0)[c]{1986}}
\put(38.500,19.000){\color{baseblue}\rule{7.300bp}{18.360bp}}
\put(38.500,37.360){\color{teal}\rule{7.300bp}{10.800bp}}
\put(38.300,47.710){\color{rust}\rule{7.700bp}{1.150bp}}
\put(49.000,19.000){\color{baseblue}\rule{7.300bp}{16.200bp}}
\put(49.000,35.200){\color{teal}\rule{7.300bp}{19.440bp}}
\put(48.800,56.350){\color{rust}\rule{7.700bp}{1.150bp}}
\put(59.500,19.000){\color{baseblue}\rule{7.300bp}{18.360bp}}
\put(59.500,37.360){\color{teal}\rule{7.300bp}{11.880bp}}
\put(59.300,48.790){\color{rust}\rule{7.700bp}{1.150bp}}
\put(70.000,19.000){\color{baseblue}\rule{7.300bp}{18.360bp}}
\put(70.000,37.360){\color{teal}\rule{7.300bp}{11.880bp}}
\put(69.800,50.950){\color{rust}\rule{7.700bp}{1.150bp}}
\put(73.650,8.000){\makebox(0,0)[c]{1990}}
\put(80.500,19.000){\color{baseblue}\rule{7.300bp}{25.920bp}}
\put(80.500,44.920){\color{teal}\rule{7.300bp}{20.520bp}}
\put(80.300,64.990){\color{rust}\rule{7.700bp}{1.150bp}}
\put(91.000,19.000){\color{baseblue}\rule{7.300bp}{24.840bp}}
\put(91.000,43.840){\color{teal}\rule{7.300bp}{20.520bp}}
\put(90.800,63.910){\color{rust}\rule{7.700bp}{1.150bp}}
\put(101.500,19.000){\color{baseblue}\rule{7.300bp}{17.280bp}}
\put(101.500,36.280){\color{teal}\rule{7.300bp}{19.440bp}}
\put(101.300,55.270){\color{rust}\rule{7.700bp}{1.150bp}}
\put(112.000,19.000){\color{baseblue}\rule{7.300bp}{17.280bp}}
\put(112.000,36.280){\color{teal}\rule{7.300bp}{18.360bp}}
\put(111.800,56.350){\color{rust}\rule{7.700bp}{1.150bp}}
\put(122.500,19.000){\color{baseblue}\rule{7.300bp}{24.840bp}}
\put(122.500,43.840){\color{teal}\rule{7.300bp}{12.960bp}}
\put(122.300,58.510){\color{rust}\rule{7.700bp}{1.150bp}}
\put(126.150,8.000){\makebox(0,0)[c]{1995}}
\put(133.000,19.000){\color{baseblue}\rule{7.300bp}{31.320bp}}
\put(133.000,50.320){\color{teal}\rule{7.300bp}{15.120bp}}
\put(132.800,67.150){\color{rust}\rule{7.700bp}{1.150bp}}
\put(143.500,19.000){\color{baseblue}\rule{7.300bp}{10.800bp}}
\put(143.500,29.800){\color{teal}\rule{7.300bp}{25.920bp}}
\put(143.300,56.350){\color{rust}\rule{7.700bp}{1.150bp}}
\put(154.000,19.000){\color{baseblue}\rule{7.300bp}{6.480bp}}
\put(154.000,25.480){\color{teal}\rule{7.300bp}{11.880bp}}
\put(153.800,40.150){\color{rust}\rule{7.700bp}{1.150bp}}
\put(164.500,19.000){\color{baseblue}\rule{7.300bp}{43.200bp}}
\put(164.500,62.200){\color{teal}\rule{7.300bp}{17.280bp}}
\put(164.300,79.030){\color{rust}\rule{7.700bp}{1.150bp}}
\put(175.000,19.000){\color{baseblue}\rule{7.300bp}{58.320bp}}
\put(175.000,77.320){\color{teal}\rule{7.300bp}{22.680bp}}
\put(174.800,99.550){\color{rust}\rule{7.700bp}{1.150bp}}
\put(178.650,8.000){\makebox(0,0)[c]{2000}}
\put(185.500,19.000){\color{baseblue}\rule{7.300bp}{37.800bp}}
\put(185.500,56.800){\color{teal}\rule{7.300bp}{28.080bp}}
\put(185.300,85.510){\color{rust}\rule{7.700bp}{1.150bp}}
\put(196.000,19.000){\color{baseblue}\rule{7.300bp}{66.960bp}}
\put(196.000,85.960){\color{teal}\rule{7.300bp}{23.760bp}}
\put(195.800,109.270){\color{rust}\rule{7.700bp}{1.150bp}}
\put(206.500,19.000){\color{baseblue}\rule{7.300bp}{61.560bp}}
\put(206.500,80.560){\color{teal}\rule{7.300bp}{23.760bp}}
\put(206.300,106.030){\color{rust}\rule{7.700bp}{1.150bp}}
\put(217.000,19.000){\color{baseblue}\rule{7.300bp}{57.240bp}}
\put(217.000,76.240){\color{teal}\rule{7.300bp}{20.520bp}}
\put(216.800,97.390){\color{rust}\rule{7.700bp}{1.150bp}}
\put(227.500,19.000){\color{baseblue}\rule{7.300bp}{47.520bp}}
\put(227.500,66.520){\color{teal}\rule{7.300bp}{22.680bp}}
\put(227.300,91.990){\color{rust}\rule{7.700bp}{1.150bp}}
\put(231.150,8.000){\makebox(0,0)[c]{2005}}
\put(238.000,19.000){\color{baseblue}\rule{7.300bp}{44.280bp}}
\put(238.000,63.280){\color{teal}\rule{7.300bp}{27.000bp}}
\put(237.800,89.830){\color{rust}\rule{7.700bp}{1.150bp}}
\put(248.500,19.000){\color{baseblue}\rule{7.300bp}{35.640bp}}
\put(248.500,54.640){\color{teal}\rule{7.300bp}{23.760bp}}
\put(248.300,80.110){\color{rust}\rule{7.700bp}{1.150bp}}
\put(259.000,19.000){\color{baseblue}\rule{7.300bp}{37.800bp}}
\put(259.000,56.800){\color{teal}\rule{7.300bp}{21.600bp}}
\put(258.800,80.110){\color{rust}\rule{7.700bp}{1.150bp}}
\put(269.500,19.000){\color{baseblue}\rule{7.300bp}{9.720bp}}
\put(269.500,28.720){\color{teal}\rule{7.300bp}{16.200bp}}
\put(269.300,52.030){\color{rust}\rule{7.700bp}{1.150bp}}
\put(280.000,19.000){\color{baseblue}\rule{7.300bp}{8.640bp}}
\put(280.000,27.640){\color{teal}\rule{7.300bp}{6.480bp}}
\put(279.800,33.670){\color{rust}\rule{7.700bp}{1.150bp}}
\put(283.650,8.000){\makebox(0,0)[c]{2010}}
\put(290.500,19.000){\color{baseblue}\rule{7.300bp}{6.480bp}}
\put(290.500,25.480){\color{teal}\rule{7.300bp}{11.880bp}}
\put(290.300,40.150){\color{rust}\rule{7.700bp}{1.150bp}}
\put(301.000,19.000){\color{baseblue}\rule{7.300bp}{11.880bp}}
\put(301.000,30.880){\color{teal}\rule{7.300bp}{17.280bp}}
\put(300.800,47.710){\color{rust}\rule{7.700bp}{1.150bp}}
\put(311.500,19.000){\color{baseblue}\rule{7.300bp}{5.400bp}}
\put(311.500,24.400){\color{teal}\rule{7.300bp}{12.960bp}}
\put(311.300,39.070){\color{rust}\rule{7.700bp}{1.150bp}}
\put(322.000,19.000){\color{teal}\rule{7.300bp}{5.400bp}}
\put(321.800,23.950){\color{rust}\rule{7.700bp}{1.150bp}}
\put(332.300,20.710){\color{rust}\rule{7.700bp}{1.150bp}}
\put(336.150,8.000){\makebox(0,0)[c]{2015}}
\put(364.000,19.000){\color{teal}\rule{7.300bp}{1.080bp}}
\put(363.800,19.630){\color{rust}\rule{7.700bp}{1.150bp}}
\put(388.650,8.000){\makebox(0,0)[c]{2020}}
\put(416.500,19.000){\color{teal}\rule{7.300bp}{8.640bp}}
\put(416.300,30.430){\color{rust}\rule{7.700bp}{1.150bp}}
\put(427.000,19.000){\color{teal}\rule{7.300bp}{7.560bp}}
\put(426.800,27.190){\color{rust}\rule{7.700bp}{1.150bp}}
\put(437.500,19.000){\color{teal}\rule{7.300bp}{1.080bp}}
\put(437.300,21.790){\color{rust}\rule{7.700bp}{1.150bp}}
\put(441.150,8.000){\makebox(0,0)[c]{2025}}
\end{picture}\\[3pt]
{\color{baseblue}\rule{12pt}{7pt}} BY\qquad
{\color{teal}\rule{12pt}{7pt}} RCR-D additions\qquad
{\color{rust}\rule{14pt}{1.4pt}} BH total
\end{center}
\minor{Counts out of 148 regression intercepts at $q=.05$.
A blank year means that BH and both nested procedures selected nothing.}

The ten-year windows produced 485 additional selections relative to BY,
of which 331 had positive signed test returns. The portfolio Sharpe ordering
changes with the evaluation period. Over the full forty years BY had
the higher Sharpe. Over the final thirty years RCR-D was slightly higher.
Closely related spreads and repeated holdings limit the information in
these differences.

\subpage{Market exposure and serial dependence}\label{sec:market}

We keep the same 148 test portfolios in two supplementary regressions.
First add the US market excess return to the five JKP spreads. Then
use the five factors of Fama and French \cite{FF5}, including the market,
plus momentum. The external series come from the French Data Library
\cite{French}. Both
variants have six regressors plus the intercept. We divide the monthly
factor quotes by 100 and use the long--short responses unchanged.
These specifications change the meaning of alpha. We examined them
after the original historical analysis.

\tbl{Lag-one correlations in calendar time, January 1976--December 2025}\label{tab:lags}
\begin{center}\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& &\multicolumn{3}{c}{Level, $r$}&\multicolumn{2}{c}{Square, $s$}\\
\cmidrule(lr){3-5}\cmidrule(l){6-7}
Series&Count&Median&$r>.10$&$|r|>.10$&Median&$s>.15$\\
\midrule
Raw JKP & 153 & 0.084 & 61 & 62 & 0.315 & 129 \\
JKP five & 148 & 0.054 & 24 & 27 & 0.165 & 87 \\
JKP five + market & 148 & 0.060 & 26 & 29 & 0.152 & 77 \\
FF5 + momentum & 148 & 0.055 & 26 & 29 & 0.195 & 102 \\
\bottomrule
\end{tabular}
\end{center}
\minor{The first row uses raw returns. Subsequent rows use chronological
OLS residuals with a constant. For each series and its elementwise square
we compute the Pearson correlation of months 1--599 with months 2--600,
centering each slice separately. Threshold columns count series.}

Of 153 spreads, 61 have return autocorrelation above .10 and one further
spread falls below $-.10$. Persistence in squares is more widespread.
Even with the market added, 77 of 148 residual series exceed .15 in
squares. The counts are descriptive and the portfolios are dependent.
They give reason to question time invariance in the historical exercise.

\tbl{Discovery lists and held-out performance under three benchmarks}\label{tab:markets}
\begin{center}\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
&&\multicolumn{3}{c}{Full sample}&\multicolumn{3}{c}{Holdout at 5\%}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
Controls&Method&1\%&5\%&Shared&$R$&Pos.&SR\\
\midrule
JKP five & BY & 53 & 69 & 69 & 75 & 60 & 0.887 \\
 & \lead{RCR-D} & 69 & 94 & 94 & 99 & 77 & 0.868 \\
\midrule
JKP five + market & BY & 47 & 53 & 46 & 60 & 50 & 1.064 \\
 & \lead{RCR-D} & 53 & 66 & 60 & 69 & 56 & 1.042 \\
\midrule
FF5 + momentum & BY & 32 & 45 & 39 & 48 & 41 & 1.055 \\
 & \lead{RCR-D} & 45 & 56 & 49 & 55 & 46 & 1.051 \\
\bottomrule
\end{tabular}
\end{center}
\minor{Shared counts full-sample 5\% discoveries also selected by the same
method using the original five JKP controls. The holdout uses training
through 2015 and frozen hedges in 2016--2025 as in Table~\ref{tab:history}.}

Adding the market alone removes 34 of the 94 full-sample RCR-D
discoveries and adds six. With FF5 and momentum the corresponding
counts are 45 and seven. The holdout gives a second comparison.
The two six-control models add nine and seven names to their respective
BY lists, of which six and five earn positive signed returns. Neither
expansion improves the combined Sharpe. Refitting on the holdout
with 113 residual degrees of freedom, one of nine and zero of seven
pass a one-sided 5\% test in the training direction. None passes a BY
retest within the respective additions.

\subpage{Replication, interpretation and limits}\label{sec:conclusion}

\hd{A fresh test is harder to pass.}
Positive signed returns are a low bar. In a supplementary check we
froze the original discovery sets and training signs, then re-estimated
the five slopes and intercepts on 2016--2025 alone. We compared each
new intercept $t$ multiplied by its training sign to a one-sided central
Student tail with 114 degrees of freedom. This checks an intercept
under updated exposures. It changes no position in the portfolio exercise.

\tbl{Replication of training discoveries after refitting exposures}\label{tab:retest}
\begin{center}\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Training $q$&Set&Size&Same sign&Individual 5\%&BY 5\%\\
\midrule
.01 & BY & 62 & 48 & 27 & 6 \\
 & \lead{RCR-D} & 75 & 60 & 31 & 3 \\
 & Additions & 13 & 12 & 4 & 0 \\
\midrule
.05 & BY & 75 & 60 & 31 & 3 \\
 & \lead{RCR-D} & 99 & 78 & 33 & 3 \\
 & Additions & 24 & 18 & 2 & 0 \\
\bottomrule
\end{tabular}
\end{center}
\minor{The last column applies BY separately within the indicated set
to the new one-sided p-values. Each row is a separate diagnostic.
The additions are RCR-D discoveries outside BY in the original training
window. All other methods are in the replication archive.}

At the 5\% training level, 18 of 24 additions had the same sign after
refitting, compared with 17 positive means using the original hedge.
Only two passed an individual 5\% test and none passed BY across those
24. The tests use the same held-out returns as Table~\ref{tab:history}.
They supply a sensitivity analysis, without an independent second
evaluation sample or an across-row error guarantee.

\hd{What the experiment can establish.}
The Gaussian result allows unknown marginal scales, an arbitrary
cross-section, and more candidate alphas than months. The common
orthogonal invariance in time is a substantive restriction. A fixed
design conditional model also needs defensible conditioning. The five
spreads here are estimated portfolios from related assets. There is no
reason to assume their residuals exactly satisfy the conditional model.
Serial dependence, volatility clusters and construction of the hypothesis
family after looking at returns can invalidate the argument. Neither sign
agreement nor an observed Sharpe ratio estimates the false discovery rate.

\hd{Practical implications.}
The cleanest use is a single, prespecified evaluation on complete data,
with factors, level and release fixed before examining the responses.
The historical universe was assembled retrospectively and can incorporate
later research choices and data revisions. The results exclude trading,
financing and turnover costs. Even the stronger discovery lists leave
weak signals difficult to identify. The next statistical challenge is to
allow time-varying risk while maintaining the conditional accounting for
the selected rank.

\appendix
\secpage{Power above the two sufficient horizons}\label{app:upper}

We prove Theorem~\ref{thm:upper}. All high-probability statements are as
$m\to\infty$. Constants may depend on the limiting effect law and on the
fixed level. The eligibility condition eventually holds at $\nu\ge5H$,
since $H=\log m+O(1)$ by integral comparison and $5\log(1.51)>2$.
For instance $1.51^5>(11/4)^2>e^2$. With our default $\delta$,
$\delta\asymp H^{-2}$ and $1-L_0=O(1/H)$.

\subsection{Population crossings and empirical counts}\label{app:counts}

For the empirical law of \emph{parameters} at dimension $m$, let $F_m$ be
the counterpart of $F$. Use $A_m$ similarly. Differentiation gives
\[
 G'_\vartheta(p)=e^{-\vartheta^2/2}\cosh(\vartheta c(p)).
\]
It is constant for $\vartheta=0$ and strictly decreasing otherwise.
There are constants $\theta_*>0$ and $b_*>0$ with at least $b_*m$ shifts
satisfying $|\vartheta_j|\ge\theta_*$ eventually. Thus $F$ and $F_m$ for
large $m$ are strictly concave with infinite right derivative at zero,
and $F(1)<1$. This proves existence and uniqueness of the stated positive
roots. Write $\lambda_m$ for the pilot (fixed $\gamma$ or $1-\tau$), $\lambda$
for its limit and $r_m$ for the positive root of
$F_m(\lambda_m r_m)=r_m$. On compact subintervals of $(0,1]$, the functions
and their first derivatives converge uniformly, by continuity on the bounded
parameter range and a finite mesh. Hence $r_m\to r_\lambda\in(0,1)$.
The derivative of $x\mapsto F_m(\lambda_m x)$ is bounded below one by a
fixed margin near $r_m$ and to its right. The derivative of $F_m$ is bounded
away from zero there. These finite-$m$ roots avoid assuming a rate for weak
convergence of the effect laws.

Write
\[
         t_j=(\vartheta_j+Z_j)/S_j,\qquad
         S_j=N_j/(\sigma_j\sqrt\nu).
\]
The standard Gaussian vector $Z$ with correlations $\rho_{ij}$ is independent
of the full residual matrix, and $\nu S_j^2\sim\chi^2_\nu$.
For compact score cutoffs the empirical fractions calculated with $t_j$ or
$\vartheta_j+Z_j$ differ by $o_{\Prb}(\tau)$ uniformly. Here are details
that also give the required rates for step-up ranks.

For two standard normals the absolute covariance of any two indicator
functions of the individual variables is at most $C|\rho|$. When
$|\rho|\le1/2$, differentiate the joint density in $\rho$. Its log derivative
is bounded in magnitude by $C(1+x^2+y^2)$, with bounded integral against
the density. Integrate the derivative from zero. For larger correlations
the trivial bound suffices. Thus normalized Gaussian counts have variance
$O(\mathcal R_m)$. On a fixed compact interval of cutoffs, Chebyshev's
inequality on a mesh of width $1/H$ and monotonicity give uniform errors
$O_{\Prb}(1/H)$ about the expectations, since $H^3\mathcal R_m\to0$ and
Gaussian densities are bounded. The same reasoning holds for counts
restricted to nonnulls.

For $0<x<1$, exponential Markov bounds using
$\E\exp(t\chi^2_\nu)=(1-2t)^{-\nu/2}$ give
\begin{equation}
 \Prb(|S_j^2-1|>x)\le2\exp(-\nu x^2/8).
 \label{eq:chi}
\end{equation}
Indeed optimizing on each side gives exponents
$-\nu[\pm x-\log(1\pm x)]/2$, and the bracket is at least $x^2/4$.
The fraction with $|S_j-1|>H^{-1/3}$ is $o_{\Prb}(\tau)$ by Markov's
inequality. On the others the score comparison needs a displacement
$O(H^{-1/3})=o(\tau)$ of a bounded cutoff. For central Student quantiles
at probabilities in a compact subset of $(0,1)$, the shift from the
normal quantile is $O(\nu^{-1/2})$. Condition on $S_j$, use
$\E|S_j-1|\le\sqrt{2/\nu}$ and invert on a slightly enlarged compact
interval where the normal density is bounded below.

Consequently the proportion with $p_j\le qx$ equals
$F_m(x)+o_{\Prb}(\tau)$ uniformly on compact subintervals of $(0,1]$.
The result persists with additional uniform score displacements $o(\tau)$.
Changing a single count by forcing has effect at most $1/m$. At a grid
rank just below $m(r_m-b\tau)$, for any fixed $b>0$, the pilot population
fraction exceeds the rank fraction by at least a constant times $b\tau$.
All rank fractions above $r_m+b\tau$ have the reverse inequality with
that margin. This proves
\begin{equation}
 \max_i |D_i/m-r_m|=o_{\Prb}(\tau).
 \label{eq:pilot}
\end{equation}
The same argument at multiplier one treats Student and known-scale BH.
Counts at fixed compact cutoffs need no independence beyond \eqref{eq:weak}.

\subsection{A common criterion for high power}\label{app:criterion}

In each branch we will show the following on all but $o_{\Prb}(m\tau)$
pivot rows. For brevity, a uniform lower bound $r_m-o_{\Prb}(\tau)$ on
these rows means that for every fixed $b>0$ the bound $r_m-b\tau$ holds
with probability tending to one after removing that many rows.
\begin{enumerate}\smallitems
\item There is a deterministic $k_*\ge1$ with
$\log(m/k_*)=o(H\tau)$ such that every noninitial cell has $L\ge k_*$.
\item After an optional initial range ending at a grid endpoint $v_0$
with $v_0/k_*=o(\tau)$, all remaining cells have $M/m\ge r_m-o_{\Prb}(\tau)$.
One can take $v_0=.01/H$ when this holds on every noninitial cell.
\end{enumerate}

The first cell costs at most $.01/H$. The remaining BY integrand
integrates to at most $(1+H-H_{k_*})/H=o(\tau)$. Since $M\ge L$,
the pilot term up to $v_0$ after the first cell costs at most $v_0/k_*$.
Using a sum in place of the maximum for this upper bound gives
\begin{equation}
          \widehat C_i\le o_{\Prb}(\tau)+
                    \frac{u_i/m}{r_m-o_{\Prb}(\tau)} .
 \label{eq:upperprice}
\end{equation}

Put $z_m=(1-\tau/2)r_m$. By \eqref{eq:pilot}, all labels with
$p_i\le q z_m$ have $u_i\le D_i$ with probability tending to one.
Since $D_i\le K_{1,i}$, they belong to BH. For every such label outside
the exceptional rows, \eqref{eq:upperprice} ensures a BY or an extra offer,
as $1-L_0=o(\tau)$. The Gaussian population fraction $F_m(z_m)$ exceeds $r_m$ by at least a fixed multiple of $\tau$.
Indeed $z_m-\lambda_m r_m$ is bounded below by that order and the derivative
of $F_m$ is positive there. After removing exceptional rows, the remaining
count therefore still exceeds the largest required rank of the group by
\eqref{eq:pilot}. A BY requirement is at most the observed pilot rank.
The deterministic release selects this whole remaining group. This step
uses the largest feasible set and allows holes in the marginal ordering.

Conversely every offered label, including each BY member, satisfies
$u_i\le D_i$. Thus either release differs by $o_{\Prb}(m)$ labels from
$\{p_i\le qr_\lambda\}$, by the empirical count estimates. When
$\lambda=1$, the Student and known-scale BH sets also differ on
$o_{\Prb}(m)$ labels by the scale comparison. Applying the count estimates
to the nonnulls and using bounded convergence in mean proves the power
claims. Finally, BY requires $p_i\le q/H$. Under a bounded shift its
probability is at most $e^{\vartheta_i^2/2}\sqrt{q/H}$ by Cauchy--Schwarz
with the Gaussian likelihood ratio. Hence BY power vanishes.

\subsection{The simultaneous intervals}\label{app:box}

First suppose $\nu/H^{3/2}\to\infty$. Use
$\tau=H^{-1/4}+\sqrt{H^{3/2}/\nu}$, or simply $H^{-1/4}$ when $\nu\ge H^2$.
The chi-square and Gaussian tail bounds imply, by a union bound,
\[
 \max_j |S_j-1|=O_{\Prb}(\sqrt{H/\nu}),\qquad
 \max_j |t_j|=O_{\Prb}(\sqrt H).
\]
All pivot quantiles after the initial cell are $O(\sqrt H)$, and
$\kappa=O(\sqrt{H/\nu})$ by \eqref{eq:ttail}. Indeed for a large fixed $C$
the central tail at $C\sqrt H$ is smaller than $\exp(-H-O(\log H))$
for any fixed coefficient in the second term, since $\nu/H\to\infty$.

Take a constant $A_0>4/\theta_*$ and put
\[
 x=A_0\log H,\quad f=\exp(-x^2/2),\quad k_*=\floor{mf}.
\]
We have $\log(m/k_*)=O((\log H)^2)=o(H\tau)$. For a large fixed $C_0$,
call a pair exceptional if
\[
             |d_{ij}|>d_*:=H^{-1}+C_0\log H/\sqrt\nu .
\]
The expected fraction of exceptional pairs is at most
$H\mathcal R_m+8\exp[-C_0^2(\log H)^2/128]$. To verify this, for standardized
Gaussian residual vectors $U,V$ of length $\nu$ use \eqref{eq:chi}
on $\norm U^2/\nu,\norm V^2/\nu$ and
$\norm{U\pm V}^2/[2\nu(1\pm\rho)]$. If all differ from one by at most
$t/4$, polarization bounds the empirical covariance error by $t/4$.
The product of empirical standard deviations lies in $[1-t/4,1+t/4]$,
so the correlation error is below $t$ for $0<t<1$. At $|\rho|=1$ the
correlation is exact. Apply this with $t=C_0\log H/\sqrt\nu$ and count
the pairs with $|\rho|>1/H$ separately.
Taking $C_0$ large enough and applying Markov, all but $o_{\Prb}(m\tau)$
rows have at most $mf/4$ exceptional neighbors.

On the high-probability score event, throughout all noninitial cells,
$|\Delta|=O(\sqrt{H/\nu})$, $w/w_0=1+O(H/\nu)$, and $w_0$ is bounded
away from zero. For nonexceptional pairs the absolute nominal displacement
is $O(d_*\sqrt H)$ and $e_N=O(H^{3/2}/\nu)$. By the triangle inequality
in the denominator, $\sqrt{g^2+h_D^2}\le1+O(H/\nu)$ since
$e_D=O(H/\nu)$. Hence the actual lower endpoint scores satisfy
\[
 T^-_j\ge |t_j|-
 O\left(H^{-1/2}+\frac{\sqrt H\log H}{\sqrt\nu}+
                   \frac{H^{3/2}}{\nu}\right)=|t_j|-o(\tau).
\]
The $o(\tau)$ assertion follows directly for $\nu\ge H^2$ and otherwise
uses $(\log H)/H^{1/4}\to0$. Deleting $mf/4+1=o(m\tau)$ labels therefore
preserves a pilot crossing at $\floor{m(r_m-b\tau)}$ for any fixed $b>0$,
by the same strict margin as in \eqref{eq:pilot}.

It remains to ensure the tiny BY price. The folded Student tail at
$x+\theta_*/4$ is bounded above by
\[
 f\exp\{-x\theta_*/4+O(1)+O(x^4/\nu)\}=o(f/H)
\]
by \eqref{eq:ttail}, so this score suffices at BY rank $k_*$.
Among the $b_*m$ or more labels with $|\vartheta_j|\ge\theta_*$,
count those with $\operatorname{sign}(\vartheta_j)Z_j\ge x-\theta_*/4$.
Their marginal probability divided by $f$ diverges, by integrating the
normal density over an interval of length $1/x$. The variance bound
$O(\mathcal R_m)=o(f^2)$ for normalized counts ensures at least $3mf$
such labels with high probability. Each has $|t_j|\ge x+\theta_*/2$
eventually on the uniform scale event, since $x\sqrt{H/\nu}\to0$.
After the exceptional neighbors and pivot are removed, these labels
still witness $L\ge k_*$ throughout. This verifies both requirements
of Appendix~\ref{app:criterion}.

\subsection{A concentration estimate for residual directions}\label{app:pair}

It remains to handle $5H\le\nu<H^2$. Then $r=(\log H)^2$,
$\log\Psi(r)=r^2/2+o(1)$ by Taylor expansion, and
\eqref{eq:switch} selects the joint version eventually. All statements
below use $\tau=H^{-1/4}$.

We need rare coincidences of a residual direction and a large test score.
The following estimate allows weak correlations between all columns.
Let $W_{ij}(X_i,X_j)\in[0,L_*]$ be arbitrary measurable pair functions
and let $p_{ij}(X_i)$ be their expectations when column $j$ is replaced by
an independent copy drawn from its marginal law. Then
\begin{equation}
 \E\frac1m\sum_i\left[\frac1m\sum_{j\ne i}(W_{ij}-p_{ij})\right]^2
 \le C L_*^2\{m^{-1}+(\nu+1)\mathcal R_m\}.
 \label{eq:pair}
\end{equation}
Indeed expand the squares. Repeated indices cost at most $L_*^2/m$.
For distinct $i,j,k$ the centered product has zero expectation if the
three columns are independent. The total variation distance to this
product law is at most
$C(\nu+1)(|\rho_{ij}|+|\rho_{ik}|+|\rho_{jk}|)$.
To see it, center and standardize, then telescope over the independent
rows. For a single row the bound is trivial if a correlation exceeds
$1/4$ in absolute value. Otherwise interpolate from the identity to the
three-dimensional correlation matrix along the segment $I+tD$. All
eigenvalues are in $[1/2,3/2]$ by the row-sum bound. The log density
derivative is
\[
 \tfrac12\{x^\top(I+tD)^{-1}D(I+tD)^{-1}x
                      -\mathrm{tr}((I+tD)^{-1}D)\}.
\]
Its mean absolute value is bounded by $C\sum_{a<b}|D_{ab}|$ from
$\E\norm{x}^2=3$. Integrating proves the claim. This also proves
\eqref{eq:pair} after summation.

There are $O(1+r^2)$ cells because the angular range has length below
$\pi/2$. Apply \eqref{eq:pair} to that many arrays with
$L_*\le\exp(r^2/2)=m^{o(1)}$. Taking $\xi\le1$ without loss, Markov's
inequality shows that outside $o_{\Prb}(m\tau)$ pivot rows, all corresponding
empirical row averages differ from their independent-column expectations
by at most $m^{-\xi/8}$ simultaneously. Indeed the expected fraction of
exceptions is bounded by
$C(1+r^2)\exp(r^2)m^{\xi/4}\{m^{-1}+(\nu+1)\mathcal R_m\}=o(\tau)$.
The functions may depend on the observed sign and magnitude of the pivot.

\subsection{A joint witness on every angular cell}\label{app:joint}

Under the independent replacement used in \eqref{eq:pair},
$y_j=\sqrt\nu\,d_{ij}/\sqrt{1-d_{ij}^2}$ has the law
$\sqrt\nu\,Z/\chi_{\nu-1}$ with independent standard normal $Z$ and chi
variable. It is independent of $t_j$ because the Gaussian residual
direction is independent of its length and the column mean. Its density
is proportional to $(1+y^2/\nu)^{-\nu/2}$, by changing variables in this
ratio. The normalizing multiplier is bounded below uniformly for large
$\nu$, since the integrand decreases with $\nu$ and is integrable for
$\nu=3$. By \eqref{eq:ttail},
$\Prb(\Psi(y_j)>t)\le1/t$ on $1\le t\le\Psi(r)$, so
$\E\Psi(y_j)\le1+\log\Psi(r)=O(r^2)$.

Discard pivots with $|t_i|>2\sqrt{\log H}$. Their expected fraction is
$o(\tau)$ by the same likelihood-ratio inequality used for BY and
\eqref{eq:ttail}, since the central tail is at most $H^{-2+o(1)}$.
On the remaining rows $w_0^{-p_*}\le H^2$.
Applying \eqref{eq:pair} to the bounded weights $\Psi(y_j)$ shows that,
except for $o_{\Prb}(m\tau)$ rows,
\begin{equation}
 J_i\le 1+O\left(m H^4 r^2 e^{-r^2/2}\right)=o(k_*),
 \qquad k_*=\floor{mH^{10} e^{-r^2/2}}.
 \label{eq:except}
\end{equation}
Here $k_*=m^{1-o(1)}$, $k_*/m\to0$ and $\log(m/k_*)=O(r^2)=o(H\tau)$.
Notice that \eqref{eq:except} controls the \emph{computed} allowance.
We need no coverage event for this power argument.

Fix the angular midpoint $(z',w')$ of each noninitial arc using only
the grid and the pivot sign.
Throughout these arcs $w\ge1/2$ eventually. In fact
$.01q/(mH)\le 2\overline F_\nu(c_\nu(\beta v))\le w^\nu$ and $\nu\ge5H$.
For the pool $|\vartheta_j|\ge\theta_*$ write $\sigma'_j=\operatorname{sign}
(\vartheta_j)$. Count neighbors satisfying
\begin{equation}
       |\sigma'_j y_j-rz'|\le1/r,\qquad
       \sigma'_j t_j\ge r w'+\theta_*/2.
 \label{eq:hit}
\end{equation}
Under independent replacement the first event has probability at least
$c_1 r^{-1}\exp(-r^2 z'^2/2)$, by the density bound on an interval of length
$2/r$ and $\log(1+x)\le x$. For the second require
$S_j\le1+\theta_*/(8r)$ and $\sigma'_j Z_j\ge rw'-\theta_*/4$.
These suffice for large $m$, and the scale condition has probability
tending to one by \eqref{eq:chi}. Integrating the normal density over a
length $1/r$, independence gives the joint lower bound
\[
 \frac{c_2}{r^2}
   \exp\left\{-\frac{r^2 z'^2}{2}
                   -\frac{(rw'-\theta_*/4)^2}{2}\right\}
 \ \ge\ \frac{c_3}{r^2}e^{-r^2/2+\theta_*r/8}
 \ \gg\ \frac{k_*}{m}.
\]
The last relation uses $r=(\log H)^2$. Since $m^{-\xi/8}=o(k_*/m)$,
\eqref{eq:pair} applied to the indicators, including the deterministic
pool restriction, ensures at least $3k_*$ such hits on each arc of every
remaining row, after discarding $o_{\Prb}(m\tau)$ more rows.

\hd{Why these hits survive the envelope.}
For a hit, $\sqrt\nu d=y_j+O(r^3/\nu)$, $g=1+O(r^2/\nu)$,
$|z_0|\le r/\sqrt\nu$ and $w_0=1+O(r^2/\nu)$. Because $w'\ge1/2$,
\[
 \sqrt\nu\,\kappa_j\le r w'+O(1/r+r^2/\sqrt\nu).
\]
Indeed $y_j^2=r^2 z'^2+O(1)$, and this bound follows from
\eqref{eq:joint}. Each of $z,w$ varies by at most $1/r^2$ on the cell.
Thus the signed nominal shift $\sigma'_j d x(v)$ is at least
$r z'^2-o(1)$ even at its least favorable endpoint.
The subtracted width is at most $r w'(1-w')+o(1)$ since
$\cos\Delta=zz_0+ww_0=w'+O(r^{-2}+r/\sqrt\nu)$.
Consequently the entire numerator interval on the indicated side is bounded
below by
\[
       r w'+\theta_*/2+r z'^2-rw'(1-w')-o(1)
             =r+\theta_*/2-o(1).
\]
Here $h_D=O(r/\sqrt\nu)$ and the upper denominator is at most
$1+O(r^2/\nu)$. The resulting lower score exceeds $r+\theta_*/3$ eventually,
because every fixed power of $r$ is $o(\sqrt\nu)$.
By \eqref{eq:ttail} the BY cutoff at $k_*$ is at most $r$, since
\[
       2\overline F_\nu(r)\le e^{-r^2/2+O(r^4/\nu)}
                    =o(q k_*/(mH)).
\]
After subtracting $J_i$, we have $L\ge k_*$ as required. The cancellation
above is the reason for using the joint planar length. A radius unrelated
to $y_j$ would lose the term that offsets the change in the nominal shift.

\hd{Pilot ranks on the remaining interval.}
The bulk endpoint $v_0=m\exp(-r^2)$ is interior eventually and
$v_0/k_*=o(\tau)$. For $v\ge v_0$ the absolute pivot quantile is at most
$2r$ eventually by \eqref{eq:ttail}. By \eqref{eq:pair}, the fraction of
neighbors with $|y_j|>2r$ is $o(\tau)$ on all but $o_{\Prb}(m\tau)$ rows,
using the independent-replacement tail
$(1+4r^2/\nu)^{-p_*/2}$. On the others $|d|\le2r/\sqrt\nu$ and
$\kappa_j\le r/\sqrt\nu$ by Cauchy--Schwarz. Over each bulk arc the nominal
shift and lost numerator width together are $O(r^2/\sqrt\nu+r^3/\nu)$.
The upper denominator is at most $1+O(r^2/\nu)$. At a bounded critical
score the total required displacement is $o(\tau)$. This is a comparison
at the cutoff and needs no bound on the largest neighbor score.
The pilot margin at $\floor{m(r_m-b\tau)}$ now survives these losses,
the discarded neighbors, removal of the pivot and subtraction of $J_i$.
This proves the second requirement of Appendix~\ref{app:criterion}.

Finally $\log\Psi(r)=r^2/2+o(1)$ and $\log(2/\delta)=O(\log H)$ ensure
the joint branch is used eventually on the subsequence $\nu<H^2$.
Combining with Appendix~\ref{app:box} proves Theorem~\ref{thm:upper}.
\hfill$\square$

\secpage{The threshold caused by simultaneous intervals}\label{app:lower}

We prove Theorem~\ref{thm:lower}. First suppose $0<a<\infty$.
At this scale a typical sample correlation has negligible effect.
A rare sample correlation of order $1/\sqrt H$ has a nonvanishing effect,
and its probability cost matters at small ranks.

\subsection{The probability of a lower-score hit}\label{app:rare}

Condition on the entire pivot column with $|t_i|\le C$ for a fixed $C$.
For every other column write $t_j=(\vartheta_j+Z_j)/S_j$ as in
Appendix~\ref{app:counts}. The correlation $d=d_{ij}$ is a spherical
coordinate in dimension $\nu$, independent of $S_j$ and $Z_j$ by the
Gaussian length-direction decomposition. The triples are independent across
neighbors. All estimates below are uniform in such conditioning columns.

Let $v_l\le v_r$ be the endpoints of a noninitial cell with
$\log(m/v_l)/H\to\lambda$ and $\log(m/v_r)/H\to\mu$, where
$0\le\mu\le\lambda\le1$. Set $b_\lambda=\sqrt2\,\lambda/a$.
For $x\to\infty$, $x/\sqrt{2H}\to\sqrt u$, $0\le u\le1$, write
$D_\nu(x)=2\overline F_\nu(x)$. We claim that
\begin{equation}
 \frac1x\log\frac{\Prb(T_j^-\ge x\mid X_i)}{D_\nu(x)}
     =|\vartheta_j|-b_\lambda+\frac{\sqrt2\,\mu\sqrt u}{a}+o(1).
 \label{eq:rare}
\end{equation}
For bounded $x$ bounded away from zero the hit probability instead differs
from $\Prb(|Z+\vartheta_j|\ge x+b_\lambda)$ by $o(1)$ for $Z\sim N(0,1)$.

For the calculation, $D_\nu(t)\ge2\Q(t)$ by Jensen's inequality applied
to $\Q(t\sqrt y)$, convex for $y>0$. A normal tail integral over a segment
of length $1/t$ and \eqref{eq:ttail} give
$\log D_\nu(t)\sim-t^2/2$ for diverging $t=O(\sqrt H)$.
In particular the absolute trial scores at the endpoints, divided by
$\sqrt{2H}$, converge to $\sqrt\lambda,\sqrt\mu$, and
$\kappa\sim\sqrt{2H/\nu}$. This follows by bracketing quantiles at
constant multiples of $\sqrt H$, since $\log(1/\delta)=O(\log H)$.

Outside an event of probability $\exp[-\omega(H)]$ we have
$|S_j-1|,|d|\le H^{-1/8}$ by \eqref{eq:chi} and the spherical bound
$\E e^{td}\le e^{t^2/(2\nu)}$. To see the latter, the even moments of
$d$ are $(2l-1)!!/[\nu(\nu+2)\cdots(\nu+2l-2)]$ by dividing the
Gaussian moments by the independent length moments. Odd moments vanish.
Expand the exponential. The exceptional probability is negligible even
relative to $D_\nu(x)e^{-C'x}$ for every fixed $C'$.

On this event of high probability,
\[
 e_N=b_\lambda+o(1),\quad e_D=O(H^{-1/2}),\quad
 \sqrt{g^2+h_D^2}=1+o(H^{-1/2}),\quad
 x(v_r)=s\sqrt{2\mu H}+o(\sqrt H).
\]
Indeed $\max\Delta^2=(2\lambda+o(1))H/\nu$ gives the first formula.
For the denominator use $w/w_0=1+O(H^{-1/2})$ and
$g^2=1-d^2$. The difference of its square from one is bounded in absolute value
by a constant times $(d^2+|d|)H^{-1/2}+H^{-1}$.
Since $d=O_{\Prb}(1/\sqrt\nu)$, these estimates also prove the bounded
cutoff assertion by convergence and the bounded normal density.

For the upper bound in \eqref{eq:rare}, a hit requires, for one sign
$\zeta=\pm1$,
\[
 \zeta Z_j\ge xS_j+S_j(b_\lambda+o(1))-\zeta\vartheta_j
                       -S_j\zeta d\,x(v_r).
\]
Here and below the $o(1)$ in a cutoff can be taken deterministic, with
the favorable sign for the relevant inequality. Write
$h(t)=\phi(t)/\Q(t)$ for the normal hazard. For $t>0$,
$t<h(t)\le t+1/t$ by integration by parts, and $h'=h(h-t)>0$
on the real line. Hence $\Q(t-y)\le\Q(t)\exp(h(t)y)$ for all real $y$.
Condition on $S_j$, use this bound and the spherical moment estimate.
Enlarge the truncated exponential integral in $d$ to the full sphere.
For a good scale, the conditional probability on the good correlation
event, for one sign, is at most
\[
 \Q(xS_j)\exp\left\{
  x(|\vartheta_j|-b_\lambda+o(1))+
  \frac{h(xS_j)^2 S_j^2 x(v_r)^2}{2\nu}\right\}.
\]
Dividing the last exponent term by $x$ gives
$\sqrt2\,\mu\sqrt u/a+o(1)$. Sum the two signs and integrate, using
$2\E\Q(xS_j)=D_\nu(x)$.

For the lower bound take $\zeta\vartheta_j=|\vartheta_j|$. When
$u,\mu>0$, require $\zeta s d\sqrt H\in[D,D+\eta]$ for fixed
$D,\eta>0$. By the spherical coordinate density proportional to
$(1-d^2)^{(\nu-3)/2}$, with normalizer at least $1/2$, this event has
log probability at least
$-(a/2)(D+\eta)^2\sqrt H+o(\sqrt H)$.

Throughout the cell,
$\zeta d x(v)\ge D\sqrt{2\mu}+o(1)$ by monotonicity. It therefore
suffices that
\[
    \zeta Z_j\ge xS_j+b_\lambda-|\vartheta_j|-D\sqrt{2\mu}+o(1).
\]
For bounded shifts $z$,
$\log[\Q(xS_j+z)/\Q(xS_j)]=-xz+o(x)$ uniformly on the good scale
event by the same hazard bounds. Integrate on this event, divide the log
ratio by $x$ and send $\eta$ down to zero. The gain over
$|\vartheta_j|-b_\lambda$ is at least
\[
        D\sqrt{2\mu}-\frac{aD^2}{2\sqrt{2u}},
\]
maximized at $D=2\sqrt{\mu u}/a$. If $u\mu=0$ use
$|d|\le2/\sqrt\nu$ instead, an event of probability at least $3/4$
by the second moment. Its displacement is $o(1)$. This proves
\eqref{eq:rare}, uniformly over bounded shifts.

\subsection{Loss of all power below the threshold}\label{app:loss}

First take $K$ fixed, with $\mu=j/K,\lambda=(j+1)/K$ attaining the
maximum in \eqref{eq:critical}. The corresponding endpoints are
$v_l=m(.01/(Hm))^\lambda$, $v_r=m(.01/(Hm))^\mu$.
Take $\epsilon>0$ so small that $\mu+\epsilon<1$ and
\[
                  B-b_\lambda+\sqrt2\,\mu\sqrt{\mu+\epsilon}/a<0.
\]
At ranks $k\ge k_0=\ceil{m^{1-\mu-\epsilon}}$ the pilot cutoff
$x=c_\nu(q\gamma_m k/m)$ has $x^2/(2H)\le\mu+\epsilon+o(1)$.
Uniformly over these ranks and neighbors, the hit probability is at most
$(1+o(1))q\gamma_m k/m$. Indeed on any sequence one can pass to a
subsequence with a diverging or bounded cutoff and a limiting $x^2/(2H)$.
In the first case \eqref{eq:rare} gives a vanishing ratio to $D_\nu(x)$.
In the second use $b_\lambda>B$, the bounded cutoff comparison and
$D_\nu(x)=2\Q(x)+o(1)$, bounded away from zero.

A crossing needs at least $k-1$ hits. Their mean is at most $.75k$ for
large $m$. Conditional independence and the exponential Markov bound
give probability at most $\exp[-t(k-1)+.75k(e^t-1)]$ for $t>0$,
exponentially small for a small fixed $t$. Summing yields $M<k_0$
with probability tending to one. On $[v_l,v_r]\cap[0,u_i]$ the pilot
term then costs at least a fixed positive multiple of $v_r/k_0\to\infty$,
since $u_i/m\ge 2\Q(C)/q$.

For \emph{any} subdivision take $\lambda=\mu=4/9$ and
$V=m^{1-\mu}$. For a cell meeting $[V,2V]$ a hit necessarily satisfies
the upper-bound test in Appendix~\ref{app:rare} at a point of the
intersection. To bound all these tests by one event, use the smallest
$e_N$ and smallest denominator over the singletons in $[V,2V]$ and
the larger of the two signed endpoint displacements there. The estimates
of that appendix are uniform throughout this range. The two possible
endpoints introduce at most a factor two for diverging cutoffs, absorbed
in $o(x)$ on the log scale. At bounded cutoffs both displacements converge
to zero in probability, giving the same folded-normal bound without a
factor two. Thus the same independent necessary hits work simultaneously
on all the intersecting cells. The condition on $\epsilon$ holds because
$\mu-\mu^{3/2}=4/27$. The pilot price is at least $V/k_0\to\infty$
with high probability.

It follows that a bounded pivot cannot get an extra offer except with
vanishing probability, uniformly in the label. The pivot statistics are
uniformly tight here. Let $C\to\infty$ and use the vanishing marginal BY
probability proved in Appendix~\ref{app:criterion}. This proves the
assertions about zero expected power for $a>0$.

\subsection{Attainment and the role of the last cell}\label{app:gain}

Suppose now $a>a_K$ with the stated dense assumptions. For any cell
with $\mu=j/K>0$, $\lambda=(j+1)/K$, choose $0<u<\mu$ sufficiently
near $\mu$ that
\[
                     B-b_\lambda+\sqrt2\,\mu\sqrt u/a>0.
\]
At $k=\floor{m^{1-u}}$ and $x=c_\nu(qk/(Hm))$,
$x/\sqrt{2H}\to\sqrt u$. For a fixed positive fraction of neighbors
with $|\vartheta_j|$ sufficiently close to $B$, the probability of a
lower BY hit is at least $[qk/(Hm)]\exp(\eta x)$ for some fixed $\eta>0$,
by \eqref{eq:rare}. Hence the expected number divided by $k$ diverges,
and the variance is at most the mean by conditional independence.
With probability tending to one, $M\ge L\ge k$ and the price is at most
$v_r/k=o(1)$. There are only finitely many such cells. The initial cell
also costs $o(1)$.

On the last cell $\mu=0$ and $b=b_{1/K}<B$. Take
$k=\floor{m\exp[-(D\log H)^2/2]}$ for a sufficiently large constant
$D$. The BY cutoff satisfies $x\sim D\log H$. Apply \eqref{eq:rare}
at $u=0$ with $\eta=(B-b)/2$ and $D\eta>2$ to see again that $L\ge k$
with probability tending to one. Its BY integral is bounded by
$(1+H-H_k)/H=o(1)$.

To treat its pilot rank, first verify uniqueness of $s_b$. In the score
coordinate $z=c(q\gamma x)$, consider the difference
\[
 D(z)=\int\{\Q(z+b-\vartheta)+\Q(z+b+\vartheta)\}\dd P(\vartheta)
                             -2\Q(z)/(q\gamma).
\]

Its derivative divided by $2\phi(z)$ is $1/(q\gamma)$ minus
$\E\exp[(W-b)z-(W-b)^2/2]$, where $W$ has law $P$ symmetrized
by an independent fair sign. This expectation is convex, is at most
one at zero, and diverges since $\Prb(W>b)>0$. It therefore crosses
$1/(q\gamma)$ exactly once on $z>0$. The difference starts negative,
increases and then decreases to zero. It has a unique simple root,
which exceeds $c(q\gamma)$ since $D(c(q\gamma))<0$.
Thus $F_b(\gamma x)-x$ crosses strictly from positive to negative at
$s_b$, and $s_b<r_\gamma$ if $b>0$. The roots are continuous in
$b<B$ by the strict crossing.

The bounded cutoff assertion of Appendix~\ref{app:rare} gives
$M/m\to s_b$ in conditional probability. Indeed conditional independence
gives convergence of counts at any finite mesh of positive rank fractions,
by Chebyshev's inequality and convergence of the effect law. Monotonicity
and continuity then give uniform convergence on compact subintervals of
$(0,1]$. The strict crossing excludes all larger ranks separated from the
root and supplies a witness just below it.

For $u_i\le D_i$ the last pilot integral is
$(u_i-v_l)_+/M$, with $v_l=o(m)$. Since the other contributions vanish,
the price differs from $(u_i/m)/s_b$ by $o_{\Prb}(1)$ for each bounded
priced pivot, uniformly in the conditional estimates above. Equivalently,
the exceptional probability for a discrepancy exceeding any fixed tolerance
together with eligibility and a bounded pivot tends uniformly to zero.
By tightness and Markov's inequality the exceptional fraction vanishes.

By \eqref{eq:pilot}, $D_i/m\to r_\gamma$ uniformly. By restoration,
$u_i\le D_i$ ensures BH membership. Since $L_0\to1$, the set of positive
charges therefore differs from $\{p_i\le q s_b\}$ on $o_{\Prb}(m)$
labels. To see this, omit BY members, which have vanishing fraction, use
a fixed tolerance on both sides of the cutoff and then shrink it by
continuity of $F$. Its limiting fraction is $f=F(s_b)$, and the fraction
of nonnulls offered is $A(s_b)$.

If $f>r_\gamma$, all offers are feasible together with high probability.
If $f<r_\gamma$, even their total count falls short of the minimum
non-BY requirement with high probability. This proves the deterministic
claim. For each non-BY offer the sum of pairwise minimum charges in
\eqref{eq:lot} is $f/r_\gamma+o_{\Prb}(1)$ uniformly. Indeed each
pair of positive non-BY charges, including the diagonal, contributes
$(1/r_\gamma+o_{\Prb}(1))/m$. The BY contribution to this sum for $i$
is $R_{1/H}/D_i=o_{\Prb}(1)$. Taking conditional expectations and using
boundedness proves the randomized formula, including $f=r_\gamma$.
The realized fraction with a single common draw need not concentrate.

\hd{Refining the grid.} Subdivision increases $L,M$ weakly and decreases
$U$ weakly, so prices can only fall. For $a>a_\infty$ fix $K$ so large
that $\sqrt2(4/27+2/K)<aB$. In the normalized log coordinate of the
theorem, every fine cell eventually fits into a window
$[j/K,(j+2)/K]$, $0\le j\le K-2$. Assign each to one such window.
Their combined cost is bounded by the sum of the full window costs
even if windows overlap. For $j>0$, $\lambda-\mu^{3/2}\le4/27+2/K$,
so the same witness gives cost $o_{\Prb}(1)$ for each window.
For $j=0$ the last-cell argument gives a vanishing BY integral
and a pilot cost bounded by $(u_i/m)/s_{2\sqrt2/(Ka)}+o_{\Prb}(1)$
on eligible bounded pivots. As $K$ increases this root tends to
$r_\gamma$. Fix $z<r_\gamma$ close enough that $F(z)>r_\gamma$, then
$K$ large enough that the root exceeds $z$. All but a vanishing fraction
of the labels with $p_i\le qz$ qualify and meet their ranks together,
by the preceding tightness and count arguments. Let $z\uparrow r_\gamma$.
The matching upper bound follows from $u_i\le D_i$ and \eqref{eq:pilot}.

\hd{Why strict thresholds matter.}
At $a=a_K$ for $K\ge2$ the first-order scaling alone does not specify a
unique limit of randomized power in the dense model. Fix a sequence of
effect arrays as in the theorem. At constants just above $a_K$ the
right limit is positive since $d_K>1/K$ and hence the limiting $b<B$.
Below the threshold the limit is zero. Take constants tending to $a_K$
from either side and, for each, use the integer part of that constant
times $H^{3/2}$ for the degrees of freedom. For the $j$th constant choose
an increasing starting dimension beyond which power differs by at most
$1/j$ from its limit. Use each constant up to the next starting dimension.
This constructs two sequences with the same limiting ratio and different
limits of power. The same argument applies to a distinct deterministic
threshold above $a_K$.

\subsection{The remaining case of a vanishing ratio}

We give details for $\nu/H^{3/2}\to0$. To avoid confusion with this
limiting ratio, in the following calculation $a$ denotes a local score
increment.

\begin{proof}[Completion of Theorem~\ref{thm:lower}]
Write $B>0$ for a uniform bound on $|\vartheta_j|$. The earlier BY
estimate $e^{B^2/2}\sqrt{q/H}$ applies even on subsequences with bounded
$\nu$. We need only consider the active regime \eqref{eq:range}, where
$\nu\ge H$ for all large $m$. Fix a pivot with $|t_i|\le b$, for arbitrary
fixed $b<\infty$, and condition on its entire column. We bound the probability
of an extra offer uniformly in such pivots. Independence of the other columns
is used here.

Take a small fixed $\eps>0$, to be specified by inequalities below, and put
$V=m^{1-\eps}$, $J=\ceil{m^{1-2\eps}}$. On $V\le v\le2V$, the absolute
central Student score $t'=c_\nu(\beta v)$ is between
$\sqrt{\eps H}$ and $4\sqrt{\eps H}$ eventually. For every $k\ge J$ the
pilot cutoff $x=c_\nu(q\gamma_m k/m)$ satisfies
$c(q)\le x\le4\sqrt{\eps H}$. To check the upper bounds, for $\eps\le1/16$,
\eqref{eq:ttail} at $4\sqrt{\eps H}$ is at most $\exp(-4\eps H)$
since $\nu\ge H$ and $\log(1+u)\ge u/2$ on $[0,1]$. This is smaller than
$q m^{-2\eps}/H$ eventually. For the lower bounds,
$2\overline F_\nu(y)\ge2\Q(y)$ by Jensen's inequality applied to
$\Q(y\sqrt s)$, convex for $s>0$. A normal tail integral over length $1/y$
then suffices at $\sqrt{\eps H}$. Similarly $\kappa\ge\sqrt{H/\nu}$
eventually. In the rest of this proof unspecified constants can be chosen
independently of sufficiently small $\eps$. The starting index can depend on
$\eps,b,B$.

Take any noninitial cell meeting $[V,2V]$ and one point in the intersection.
At this point $|\Delta|\asymp\sqrt{\eps H/\nu}$ by the arctangent formula.
Also $w/w_0\ge1-C\eps H/\nu$ and $|x(v)|\le L'=C\sqrt{\eps H}$
with the notation of Section~\ref{sec:cells}. For $|d_{ij}|\le1/2$,
the numerator half-width at that point is at least
\[
   \frac{\sqrt\nu\,\kappa g(1-\cos\Delta)}{w_0}
                \ \ge\ c_1\eps H^{3/2}/\nu .
\]
The cell interval contains this pointwise interval. The upper denominator
used for a lower score is at least
$\sqrt{1-d_{ij}^2+d_{ij}^2(w/w_0)^2}\ge 1-C\eps H/\nu$.
Thus a lower score reaching $x$ in that cell requires
\[
       |t_j|+L'|d_{ij}|
       \ge x+c_1\eps H^{3/2}/\nu-Cx\eps H/\nu .
\]
Choose $\eps$ small enough to absorb the last term into half the gain
using $x\le4\sqrt{\eps H}$. On $S_j\ge1/2$,
$|t_j|\le |Z_j|/S_j+2B$. The gain diverges, so the necessary condition
reduces to
\begin{equation}
       W_j+L'|d_{ij}|\ge x+a,\qquad W_j=|Z_j|/S_j,\qquad
       a=c_2\eps H^{3/2}/\nu \label{eq:lowerhit}
\end{equation}
for a fixed $c_2>0$. The same bound works on every intersecting cell.

Conditional on the pivot, $d_{ij}$ is a spherical coordinate in dimension
$\nu$, independent of the central folded Student variable $W_j$, and the
pairs are independent across neighbors. Exceptional cases $|d_{ij}|>1/2$
or $S_j<1/2$ have probability $O(\exp(-c_3\nu))=o(J/m)$ for sufficiently
small $\eps$, by \eqref{eq:cap} and \eqref{eq:chi}.

\hd{A relative tail bound.}
Let $D_\nu(x)=\Prb(W_j\ge x)$, extended by one for $x<0$, with density
$f_\nu$ on $(0,\infty)$. Uniformly in the indicated cutoffs, for $y\ge0$,
\begin{equation}
     D_\nu(x+a-y)/D_\nu(x)\le
          \exp(-xa/4+C_q x y).
     \label{eq:haz}
\end{equation}
Indeed $x+a\le\sqrt\nu$ for small $\eps$. Integrating $s f_\nu(s)/t$
over $s\ge t$ gives
$D_\nu(t)\le f_\nu(t)(\nu+t^2)/[(\nu-1)t]$. The hazard is thus at least
$x/4$ on $[x,x+a]$. On $[0,x]$ it is at most $C_q x$, since
$f_\nu(t+1/(1+t))\ge e^{-4}f_\nu(t)$ by the Student density and
$x\ge c(q)>0$. Integrating the log tail for $y\le a$ or for $y>a$
gives \eqref{eq:haz} with $C_q\ge1/4$.

For a spherical coordinate $d$, $\E\exp(s|d|)\le2\exp(s^2/(2\nu))$ for
$s\ge0$. To verify it, write a Gaussian vector as length times independent
direction. Its first coordinate has even moments $(2l-1)!!$, and the
length has even moments $\nu(\nu+2)\cdots(\nu+2l-2)$ by the chi-square
moment generating function. Expand the two signed exponentials in series.
Applying this to \eqref{eq:haz}, the probability of \eqref{eq:lowerhit}
is bounded by
\[
 2D_\nu(x)\exp\{-xa/4+C_q^2 x^2(L')^2/(2\nu)\}
          \le 2D_\nu(x)e^{-xa/8}.
\]
The last inequality follows by shrinking $\eps$ once more, since
$x(L')^2/(\nu a)\le C\sqrt{\eps}$. With this fixed choice,
$D_\nu(x)=q\gamma_m k/m$ and $a\to\infty$. Including exceptions, the
probability of a common necessary hit is $o(k/m)$ uniformly for $k\ge J$.

For a pilot lower-rank crossing at any such $k$, at least $k-1$ of these
independent necessary hits must occur. The probability at rank $k$ is
bounded by $\binom{m-1}{k-1}o(k/m)^{k-1}\le 2^{1-k}$ eventually, using
$\binom{n}{l}\le(en/l)^l$. Summing over $k\ge J$, with probability tending
to one every intersecting cell has $M<J$. Since
$u_i\ge m\,2\Q(b)/q>2V$ eventually, the pilot term over $[V,2V]$ alone
costs at least $V/J\to\infty$. No offer is possible on that event.
Finally, $t_i$ is uniformly tight for bounded effects by its normal and
chi representation. Let $b\to\infty$ after taking the probability limit,
and average over the nonnull labels. Neither release can include a label
without an offer or BY membership.
\end{proof}

\subsection{A related estimation limit}

A separate calculation explains the cost of learning every transported
numerator. Measuring the change by angle $\Delta$, the new unscaled
numerator is
\[
 b_j\cos\Delta+(h^\top X_j)\sin\Delta+\theta_j(1-\cos\Delta).
\]
This follows by rotating the two planar noise components and adding
$\theta_j$. Conditional on the pivot column, take independent unit-variance
Gaussian noise and allow arbitrary $\theta_j$ for $j\ne i$. For an angle
fixed given that column, the minimax fixed common half-width for simultaneous
absolute-error coverage $1-\delta$ of these numerators is exactly
\[
 (1-\cos\Delta)\,
 \Phi^{-1}\left(\frac{1+(1-\delta)^{1/(m-1)}}{2}\right).
\]
For $\Delta\ne0$ on the arc, subtract the known terms and divide by
$1-\cos\Delta$. Each remaining unknown mean is observed once in
$b_j\sim N(\theta_j,1)$, independently, with ancillary residuals.
The estimate $b_j$ attains the stated width. For the lower bound use
independent $N(0,s^2)$ priors on the means. Conditional on all the data
the means are independent normals with variance $s^2/(1+s^2)$.
For any common radius, the conditional mass of a box is maximized by
centering each interval at the posterior mean, by symmetry and unimodality.
Let $s\to\infty$ to obtain the lower bound, which also covers randomized
centers. At zero displacement the target is observed.

For an observed pivot of magnitude asymptotic to $\sqrt{2\log m}$ and
a bounded target score with $\log m=o(\nu)$, the angular factor is
asymptotic to $(\log m)/\nu$. At the default $\delta$ the quantile is
asymptotic to $\sqrt{2\log m}$, by the Gaussian tail bounds used above.
This is an estimation limit for this particular transport. The joint
version avoids requiring simultaneous recovery of all its numerators.

\section{Strict witnesses for fixed numerical margins}\label{app:profiles}

Use the hypotheses of Theorem~\ref{thm:upper} with the margins below
in place of vanishing margins. For Table~\ref{tab:witness} let $\pi_1=1/10$, $\gamma=.70$, and
$\epsilon_s=10^{-8},\epsilon_c=10^{-9}$. Use $F_\epsilon$ for the function
$F$ with $\epsilon$ added to every normal critical value, including for the
nulls. If $0<z<l<h<1$ and
\begin{equation}
 F_{\epsilon_s}(\gamma l)>l,\quad F(\gamma h)<h,\quad
 z<(1-\epsilon_c)l,\quad F(z)>h ,
 \label{eq:witness}
\end{equation}
then $A(z)$ and $A(h)$ bound the lower and upper limits of power.
Indeed the pilot count argument uses the fixed lower rank $\floor{ml}$
and the observed upper rank $\ceil{mh}$, with strict margins by
\eqref{eq:witness} and concavity. The small-rank witnesses in
Appendix~\ref{app:upper} have slack greater than $\epsilon_s$ for these
effect sizes. Thus the price for $p_i\le qz$ is at most $z/l+o_{\Prb}(1)$
on all but a vanishing fraction of rows. The final inequality in
\eqref{eq:witness} guarantees feasibility after their removal. All
offers have $u_i\le D_i$ as before.

Here are the integers used in the ball-arithmetic verification.
Set $l=(d-1)/10^7$, $h=(d+1)/10^7$, $z=l(1-10^{-7})$.
For the known-scale BH root use $l_0=(d_0-1)/10^7$,
$h_0=(d_0+1)/10^7$.
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
$q$&$|\vartheta|$&$d$&$d_0$\\
\midrule
.01&2.5&51926&71050\\
.01&3.0&216593&259219\\
.05&2.5&188438&241328\\
.05&3.0&450588&518380\\
\bottomrule
\end{tabular}
\end{center}
For each row the certificate checks \eqref{eq:witness} and
$F(l_0)>l_0$, $F(h_0)<h_0$. It evaluates
$A(z)/A(h_0)$ and $A(h)/A(l_0)$ before rounding, using
$c(p)=\sqrt2\,\operatorname{erfc}^{-1}(p)$. The two-sided normal tails
are equal for opposite effects of the same magnitude.

For the separation example in Section~\ref{sec:strong} the certificate
uses the following brackets, with each endpoint checked in the crossing
equation by strict sign.
\[
 \begin{array}{rcc}
 &\text{lower}&\text{upper}\\
 r_\gamma&.01884377066&.01884377068\\
 b_{\rm D}&.127405620&.127405623\\
 s_{\sqrt2/(63\cdot.12)}&.01094003806&.01094003808 .
 \end{array}
\]
It substitutes the unfavorable endpoints for $r_\gamma$ in the equation
for $b_{\rm D}$ and uses monotonicity of $F$ and $A$ to enclose the
randomized power.

\subsection{Strict improvement at fixed sample size}\label{app:strict}

\begin{proof}[Proof of Proposition~\ref{prop:strict}]
Fix a target $i$. Consider a panel with $t_i>0$, $u_i=1.1/H$,
$t_j=0$ and $d_{ij}=0$ for every $j\ne i$. Such data exist. Choose
a nonzero residual for $i$ and an orthogonal nonzero residual for every
neighbor, allowing repetition. Adjust the target along $e$ to give
the required score. BY rejects nothing, BH selects just $i$, and its
forced pilot rank $D_i$ is one at every allowed pilot.

At every trial position in a noninitial cell, $w=w(v)$ is the cosine
of the positive pivot angle $\alpha$ and $w_0=w(u_i)$ is the cosine
of $\alpha_0=\arctan(t_i/\sqrt\nu)$. Equation~\eqref{eq:cap}
with dimension $\nu+1$ gives
\[
   \max(w/w_0,w_0/w)
   \le \max(v/u_i,u_i/v)^{1/\nu}
   \le \max(mH,110)^{1/\nu}.
\]
Indeed the cap probability divided by $w^\nu$ increases with $w$.
Also $1-\cos\Delta\le |w-w_0|$ since
$2\sin^2(\Delta/2)\le2|\sin(\Delta/2)|\sin((\alpha+\alpha_0)/2)$
for two angles $\alpha,\alpha_0$ in $[0,\pi/2]$. Thus the upper
absolute neighbor score satisfies
\[
 T_j^+=e_N\le\sqrt\nu\,\kappa\,[\max(mH,110)^{1/\nu}-1].
\]

Since $\delta=1/2000$, \eqref{eq:ttail} gives
\[
 \nu\kappa^2
 \le \nu\big[(4\cdot10^6)^{2/(\nu-1)}-1\big]
 \le 53\big[(4\cdot10^6)^{1/26}-1\big]<6.5^2.
\]
For the middle step, both $\nu/(\nu-1)$ and
$(\nu-1)[\exp(c/(\nu-1))-1]$ decrease with $\nu$ for $c>0$.
For $m<20$ we have $H<4$ and $110<1.1^{53}$, so $T_j^+<.65$,
whereas $c_\nu(q/H)>.9$ since $2\Q(.9)>1/3$.
For $m\ge20$ we have $3.5<H<9$ and $18000<1.21^{53}$, so
$T_j^+<1.365$, whereas $c_\nu(q/H)>1.4$ since $2\Q(1.4)>1/7$.
The Student comparisons use Jensen's bound in Appendix~\ref{app:rare}.
All inequalities survive the stated numerical margins.

Every noninitial cell thus has $U=L=M=1$. The initial interval lies
inside $[0,u_i]$, where its integrand is also one.
Consequently $\widehat C_i=u_i\le 1.1/1.5<L_0-10^{-9}$,
and $i$ is offered and selected deterministically. The comparisons
ensuring this conclusion are strict and persist on an open neighborhood
in panel space. A positive definite Gaussian model has positive density
throughout that space, including after the stated fixed-design projection.
The strict increase for each label follows from pathwise BY inclusion.
\end{proof}

\section{One unobserved common factor}\label{app:dense}

\begin{proof}[Proof of Proposition~\ref{prop:factor}]
Let $s=\sqrt3/2$, $W=\sum_t F_t/\sqrt n$, and condition on fixed
$W\in[0,1]$. Write $a=W/2$. Unstudentized scores are conditionally
independent and their empirical distribution converges in probability to
\[
              Y_a\sim\tfrac34 N(a,s^2)+\tfrac14 N(4+a,s^2).
\]
The residuals are independent of $W$ and the unstudentized scores.
By \eqref{eq:chi} and the polarization bound in Appendix~\ref{app:box},
a union bound over $O(m^2)$ pairs gives $S_j=1+o_{\Prb}(1)$ and
$d_{ij}=1/4+o_{\Prb}(1)$ simultaneously for $i\ne j$. Thus all fixed
threshold counts transfer to the stated limit, with the $N(4+a,s^2)$
limit for the signals. BY power vanishes by the marginal argument.

We show that every label with $2.55\le t_i\le7.5$ is selected with
conditional probability tending to one, simultaneously. Put
$C(x)=c(q\gamma x)$ and use the following two rows of constants.
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
Lower pivot $x$&Upper pivot $B$&Witness fraction $k$&Neighbor score $b$\\
\midrule
2.55&3&.22&2.93\\
3&7.5&.065&4.45\\
\bottomrule
\end{tabular}
\end{center}
For each row the certificate verifies all four comparisons in
\eqref{eq:densecheck}.
\begin{equation}
 \tfrac14\Q((b-4)/s)>k,\quad b-(B-c(q))/4>C(k)+10^{-8},\quad
 \frac1{63}+\frac{2\Q(x)}{qk}<1-10^{-9},\quad
 2\Q(x)/q<.22 . \label{eq:densecheck}
\end{equation}

For these positive pivots, over all noninitial cells the lowest nominal
increment is at least $-(B-c(q))/4-o_{\Prb}(1)$. Indeed the minimum trial
score is $c_\nu(q)=c(q)+o(1)$ and the sample correlations are uniformly
positive with probability tending to one. The lost numerator width is
$O(H^{3/2}/\nu)=o(1)$, and the upper denominator is $1+O(H/\nu)$ as in
Appendix~\ref{app:box}. The many $t_j\ge b$ thus witness
$M\ge\floor{km}$. At the observation the first row of witnesses gives
$D_i\ge\floor{.22m}$ for every $i$.

The last cell starts at $v_*=m[.01/(mH)]^{1/63}$. Before this cell,
all noninitial trial scores divided by $\sqrt{\log H}$ tend uniformly
to infinity. Indeed their largest p-value is polynomially small in $m$,
while the central Student tail at any fixed multiple of $\sqrt{\log H}$
is bounded below by an inverse power of $H$ by the normal comparison.
Since all trial scores are $O(\sqrt H)$, the positive nominal increment
divided by $\sqrt{\log H}$ also diverges there. The BY critical score at
$\floor{.22m}$ is $O(\sqrt{\log H})$ by \eqref{eq:ttail}. The same
neighbors above $2.93$ therefore give $L\ge\floor{.22m}$ on these
intermediate cells. Their total BY price is at most
$v_*/\floor{.22m}=o(1)$. The last cell contributes at most
$\int_{v_*}^{m/H}(Hv)^{-1}\dd v\to1/63$ eventually. The first cell costs
$o(1)$. By \eqref{eq:densecheck} the pilot term adds at most
$2\Q(x)/(qk)+o(1)$, and $u_i\le D_i$ holds with strict slack. Restoration
at BH gives eligibility. Consequently every pivot in the two ranges is
a BY member or obtains an offer.

For feasibility the limiting fraction at pilot rank proportion $x$ is at
most $U(x)=1/4+(3/4)[\Q((C(x)-.5)/s)+\Q(C(x)/s)]$.
The certified comparisons $U(1)<.28$ and $U(.28)<.26$ successively
bound every forced pilot rank fraction below $.26$, since forcing adds
at most one label. As $C(.26)>2.605$, the largest such rank is at most one
plus the number of $|t_j|\ge2.605$ with high probability.
The candidate group is larger, since
\[
 \Prb(2.55\le Y_a<2.605)>\Prb(Y_a\le-2.605)+\Prb(Y_a>7.5).
\]
On $[l,h]=[0,.25]$ and $[.25,.5]$ the interval probability is bounded
below by taking the null mean at $l$ and the signal mean at $4+h$,
by unimodality. Evaluate the left and right tails at $a=l,h$, respectively,
for upper bounds. The resulting differences exceed $.00019$ and $.00061$.
All labels in the group are therefore feasible. Its limiting signal fraction
among the signals is at least
$1-\Q((4-2.55)/s)-\Q(3/s)>.9526$. Fatou's lemma applied to conditional expected power over
$0\le W\le1$ gives the result since
$(.5-\Q(1))>.3413$ and $.3413\cdot .9526>.325$.
\end{proof}

\section{Comparator definitions}\label{app:comparisons}

All paired methods use \eqref{eq:stats} from the same window. Define the signed
normal quantile $z_j=\Phi^{-1}(F_\nu^{\,t}(t_j))$, where $F_\nu^{\,t}$
is the central Student cdf. Then $p_j=2\Q(|z_j|)$. We evaluate the smaller
tail directly. BH and BY use $q,q/H$. Bonferroni uses $p_j\le q/m$.
The fixed screen $|t_j|\ge3$ is motivated by \cite{HLZ} and is independent of
$q$. We use it as an economic benchmark without attributing a specific
FDR level to that screen.

\hd{e-BH and randomized BY.}
Use $e(x)=\exp(-9/2)\cosh(3x)$ and reject through the largest rank $k$
whose $k$th largest $e(z_j)$ reaches $m/(qk)$ \cite{WR}. The function
integrates to one under a standard normal by symmetry and the normal moment
generating function. Randomized BY, abbreviated RU-BY, applies \eqref{eq:lot}
to $w_i=\ind\{Hu_i\le m\}/\ceil{Hu_i}$ as in \cite{BB}. We do not restrict
its output to BH. It isolates the effect of randomizing a marginal BY charge.

\hd{Anchored BY.}
We implement the unboosted general-dependence version of Ramdas
\cite[Corollary 6.1 and Table 7]{Ramdas}. For intersection size $n'$
let $f_{n'}$ be a mixture of
\[
   h_c(p)=\frac{(\Phi^{-1}(1-p/2)-c)_+}{2(\phi(c)-c\Q(c))},
\]
with $\phi$ the standard normal density. The denominator is the uniform
p-value expectation of the numerator, by integration. The frozen weights
on $c=(1.5,2,2.5,3,3.25)$ are
\[
 \begin{pmatrix}
 .50&0&.50&0&0\\
 .15&.70&0&0&.15\\
 .15&0&.60&0&.25\\
 0&.05&.45&.10&.40
 \end{pmatrix}
\]
for $n'/m$ in $(0,.1],(.1,.3],(.3,.6],(.6,1]$, respectively.
With BY set $B$ of size $b$, take the largest prefix $P_r$ of increasing
p-values containing $B$ for which every nonempty $S$ of size $n'$ satisfies
\[
     \frac{|S\cap P_r|}{r}\le\frac{|S\cap B|}{b\vee1}
        +q(1/n'-1/m)\sum_{j\in S} f_{n'}(p_j).
\]
If $b=0$ the full intersection precludes enlargement. At a fixed subset
size one minimizes right minus left by taking nonbaseline labels first,
since a baseline label has both a larger score and a nonnegative coefficient
from membership. For fixed numbers of additions and omissions the weakest
scores in each group suffice. This reduces the search to ordered counts.
The checks include exhaustive enumeration on small panels.

\subsection{Fitted conditional procedures}

For each pivot $i$ the two fitted procedures use the working Gaussian line
\[
            z_j(x)=z_j+d_{ij}(x-z_i), \qquad x\sim N(0,1),
            \qquad d_{ii}=1 .
\]
Both the marginal transformation and the Pearson row come from the training
window. Scores for other coordinates on the two rays generally differ in
absolute value. We integrate both signs with density $\phi(x)$ on $x>0$ for
each ray. These procedures are fitted versions of the stated methods. We
do not apply their conditional validity results to this substitution.

\hd{Fithian--Lei.}
Use one round of dBH \cite[Sections 2.2--2.3 and Appendix C.2.2]{FL}.
For label $i$ let $c_i$ be its BH-adjusted p-value at observation,
the minimum of $mp_{(k)}/k$ over ranks at or above its sorted index,
capped at one. Let $B_a(x)$ be ordinary BH at level $a$ on the fitted line
and $D_i(x)=|B_{.9q}(x)\cup\{i\}|$. Admit $i$ provisionally if
\[
        c_i\le2q,\qquad
        \int_{\R}\frac{\ind\{i\in B_{c_i}(x)\}}{D_i(x)}
                   \phi(x)\dd x\le q/m .
\]
We use the published computational cap $2q$ and do not iterate.
Draw independent uniforms $U_i$ and retain the provisional labels with
$U_iD_i(z_i)\le k$ at the largest $k$ with at least $k$ such labels, or none
if no rank qualifies. This rule uses the union size, which can differ from
a forced rank.

\hd{Lee--Ren.}
Use the first round of conditionally calibrated e-BH
\cite[Section 4 and Appendix E.3]{LR} with the same symmetric normal
likelihood ratio $e$ as above. Let $D_i(x)$ now be the size of the base
e-BH set on the fitted line union $\{i\}$. Substituting the observed
multiplier $m/[q e(z_i)D_i(z_i)]$ and $\E e(X)=1$ into the calibration
gives the test
\[
     \int_{\R}\frac{\ind\{e(x)D_i(x)\ge e(z_i)D_i(z_i)\}}{D_i(x)}
                       \phi(x)\dd x\le q/m .
\]
For a base member $e(z_i)D_i(z_i)\ge m/q$, so the integrand excluding
the density is at most $qe(x)/m$. All base members therefore pass. If the
base size is $r>0$, their boosted values are $m/(qr)$, and additional
passers receive $m/[q(r+1)]$. When $r=0$ only the latter expression applies.
The final e-BH set comprises precisely the passers.

\hd{Numerical integration.}
The native comparator code partitions the signed line, bounds each linear
score and its absolute value, then bounds ranks and threshold indicators
over a cell. It refines cells until the lower and upper costs lie on one
side of the decision threshold. A decision still unresolved at the iteration
limit raises an error. These numerical comparisons use floating point.
The benchmark verifier checks decisions against a separate calculation
that segments the line at crossings on small test panels.

\secpage{Reproduction and numerical scope}\label{app:repro}

The companion archive includes a single-file manuscript, a Python interface,
C++17 kernels, the JKP archive, paired ledgers and log files.
The default experiment uses 64 cells and the default $\delta$. All reported
selection methods receive only their training panel, prespecified settings
and any required independent uniforms. With five controls the public
interface first projects the panel as in Section~\ref{sec:model}.

\hd{Level of certification.}
The rational cap comparisons, population witnesses and common-factor
example are checked by exact fractions or Arb ball arithmetic
\cite{Arb}. A second program reads the original decimal returns, constructs
the Gram matrix with ball arithmetic, eliminates controls by a Schur
complement, and computes Student tail probabilities by the regularized
incomplete beta function. The identity used is
\[
 2\overline F_\nu(x)=I_{\nu/(\nu+x^2)}(\nu/2,1/2),\qquad x\ge0.
\]
It follows by substitution in the central Student density. For quantiles a
floating-point starting value is refined and the two bracket endpoints are
certified by monotonicity. Overlap at a required strict comparison stops
the program. For the two full samples and two long training samples, at both
levels, this separate calculation verified all BH, BY and rotation discovery
identities and training signs, including 286 candidate price comparisons
across pilots. The two rotation releases within each pilot coincided in
these particular windows. A further ball calculation refits each training hedge and verifies the held-out sign counts and portfolio moments from the decimal data.

Monte Carlo, rolling-window, timing and comparator calculations use
floating point. We check the native cells against a direct strip sum and
the fitted conditional integrals against small breakpoint calculations.
The portable verifier checks counts, group sizes, error accounting, nesting,
representative numerical replays in every cell and the complete JKP
replay. It uses tolerances for real-valued statistics and ignores variations
in execution time. File hashes check the contents distributed with the
study. Recomputed floating-point arrays need not match byte for byte.

\hd{Monte Carlo uncertainty.}
All panels are independent across replications and design cells in the
paired studies. For a mean of $d$ cell means with $n_j$ replicates and
within-cell sample variances $s_j^2$, the estimated variance is
$d^{-2}\sum_j s_j^2/n_j$. For a comparison, compute the difference
on each shared panel before using this expression. For a ratio $A/B$,
the archive gives the first-order standard error obtained from the linear
combination $(\Delta A-(A/B)\Delta B)/B$ evaluated at the estimates.
In the separate known-scale integration, sum over the included horizons
of each draw before estimating its variance. That integration is
independent of the paired numerator. In particular the paired BY term in
the denominator is correlated with the numerator.

For descriptive maxima we also provide simultaneous simulation intervals
for the underlying cell mean FDPs. Write $\hat p$ for a cell average and
let $N$ be the number of reported method--cell--level triples, 1,872 for
the main grid including stresses and 624 for the separate signed grid.
Within each grid take the closure of the set of $p\in(0,1)$ satisfying
\[
 n\left[\hat p\log\frac{\hat p}{p}
 +(1-\hat p)\log\frac{1-\hat p}{1-p}\right]\le \log(2N/.05),
\]
with zero times a log interpreted by continuity. Here $n$ is the number
of panels in the cell. A single bounded observation $Y\in[0,1]$ of mean
$p$ satisfies $\E e^{tY}\le1-p+pe^t$ by convexity. Apply exponential
Markov to independent observations, optimizing at
$e^t=x(1-p)/(p(1-x))$ for a tail boundary $x$ on either side of $p$.
This gives the exponential of minus the displayed divergence times $n$
with $\hat p$ replaced by $x$. The exponent is monotone in each tail.
Taking limits at zero and one and summing the two tail bounds over $N$
gives at least 95\% simultaneous coverage in exact arithmetic, without
independence among methods. We use numerical bisection. In summaries we cap a conditional FDP
at one when floating sums exceed one by rounding. The verifier checks
the outer endpoints against exact sums of the stored binary observations
using ball arithmetic. These intervals concern simulation uncertainty
under the specified generator.

\hd{Historical input.}
The public release is the \href{https://jkpfactors.com/data}{JKP Global
Factor Data} US monthly capped value-weighted file downloaded on
21 December 2026. The zip and its CSV have the respective SHA-256 digests
\begin{center}\scriptsize\ttfamily
f766aa2c7db1f97594f79f9063275161b7038e936db9ea960eac6eb7ec27ca80\\
b47dcdb54d208e458c35eb70cf350eb1897136a4c5bbad4fabaad62874d4c260
\end{center}
The unmodified input is credited to Jensen, Kelly and Pedersen \cite{JKP}
and distributed for noncommercial research under
\href{https://creativecommons.org/licenses/by-nc/4.0/}{CC BY-NC 4.0}.
The archive records the download URL, transformations and date checks.

\hd{Replaying the calculations.}
From the extracted directory use \texttt{python verify.py --portable}.
This run compiles the required kernels. It tests the
release on 4,706 small configurations by direct integration, checks
transport against explicitly rotated matrices, and compares the
accelerated rank integrals to independent breakpoint or strip
calculations. Deliberately invalid brackets, altered counts, constant
returns, incomplete rows and forecasts formed after perturbing future
data serve as controls. The scripts raise errors on a failed check.

The two ledgers contain 208,896 panels with two levels and thirteen
configurations each. The portable run checks all 5,431,296 records,
regenerates the first and last panel of each of the 96 cells and
reconstructs the paper's data tables and charts. In the original JKP
exercise it replays every window and checks all four pilot and release
combinations through the public interface. Use
\texttt{python verify.py --full} to regenerate all synthetic draws.
The public example \texttt{python run\_panel.py --demo} reproduces the
five-control list trained through December 2015.

\hd{Certification on other panels.}
For up to 2,000 tests, \texttt{certify\_panel.py} accepts monthly decimal
data, including optional control columns. It checks the 64-cell box rule
or the BY fallback with the margins above. With integer required ranks
let $D$ be their least common multiple over positive charges, taking $D=1$
if there are none. Then all $Dw_j$ and $DP_i^*$ in \eqref{eq:lot} are integers.
A single uniform integer on $\{0,\ldots,D-1\}$ below $DP_i^*$ implements
the same joint law. Required interval comparisons that cannot be resolved
stop the program without a list. A certificate concerns the supplied
decimal data. It cannot check the distributional assumptions or guarantee
FDR conditional on a successful computation.

\hd{Limits of numerical verification.}
The compiled code is intended for ordinary, well-scaled return data.
It can stop on a tail underflow or unresolved comparison. The public
interface rejects missing entries and numerical evidence of a zero
residual variance. Such an error requires investigation of the original
design. Dropping inconvenient columns after viewing their test results
can change both the hypothesis family and the decision rule.

\subpage{When the joint bound can matter}\label{app:switch}

The first guard $H_m>10$ follows from Section~\ref{sec:joint}. Summing
the reciprocals with outward rounding gives $H_{12366}<10<H_{12367}$.
There are two further constraints. Write $h=H_m$ and, for $h>10$, let
\[
 \delta(h)=\frac{.999999}{4+24h(h-1)},\qquad
 f(h,\nu)=\frac{\nu-1}{2}
    \log\!\left(1+\frac{(\log h)^4}{\nu}\right)
    -2\log\!\left(\frac{2}{\delta(h)}\right).
\]
Here $\delta(h)<1/2000$. Equation~\eqref{eq:switch} requires
both $\nu<h^2$ and $f(h,\nu)>0$. At fixed $h$, $f$ increases with
$\nu\ge1$, by $\log(1+x)>x/(1+x)$ for $x>0$.

In the range $10<h\le H_{131447}$, only $\nu\le152$ need be considered
since
\[
 152<H_{131446}^2<H_{131447}^2<153 .
\]
Moreover $f(h,152)$ is increasing throughout this range. Its derivative
with respect to $\log h$ is bounded below by
\[
 \frac{302(\log 10)^3}{152+(\log 13)^4}-4-\frac{2}{9}>0 ,
\]
since the subtracted derivative is at most $2(2h-1)/(h-1)$.
The 160-bit interval check in \texttt{tests/constants.py} gives
\[
 \begin{split}
 -3.44\,10^{-6} &< f(H_{131446},152)<-3.43\,10^{-6},\\
  9.39\,10^{-6} &< f(H_{131447},152)< 9.40\,10^{-6}.
 \end{split}
\]
At $m=131{,}447$, $\nu=152$, the integer-power comparison in
\eqref{eq:range} also holds. This proves the first possible switch
for the specified defaults and $q\le1/2$. It is a property of the tuning
rule, with no implication that this dimension is necessary for other
ways of calibrating dependence.

\hd{Reproducing the supplementary analyses.}
The two analytical examples in Section~\ref{sec:adverse} run in the
portable check and can also be verified separately with
\texttt{python verify\_bh.py} and \texttt{python verify\_plugin.py}.
They use no historical returns. The serial diagnostics for the original
data also run offline. The French series are subject to the data
library's redistribution terms, so the archive includes only summary
statistics for the two additional specifications.

To replay those specifications, obtain the monthly files in
\texttt{data/EXTERNAL.md} and add \texttt{--french DIR} to the portable
command. The verifier checks a digest of the six exact decimal series
over the study period before fitting any model. It checks the lags,
full and training BH, BY and RCR lists, subsequent signs, portfolio
moments and refits with ball arithmetic. The rolling calculations
use floating point. Without those inputs the verifier checks the
structure and consistency of the archived summaries only.

\secpage{A positive factor model where Student BH exceeds its level}\label{app:student}

We prove Proposition~\ref{prop:bh}. The numerical object is a lower sum
for the false discovery rate. There is no sampling error.
Use $m=500$, $T=600$ and $\nu=T-1=599$. Let $e$ be the normalized constant
vector and $P=I-ee^\top$ in the time dimension. Decompose the factor as
\[
 e^\top F=\eps y,\quad y\ge0,\qquad u=\norm{PF}^2,\qquad
 \mu=.65\sqrt{T/12}.
\]
By normality the fair sign $\eps$, $y^2\sim\chi^2_1$ and
$u\sim\chi^2_\nu$ are independent. The absolute Student score of the
nonnull is $\abs{\eps y+\mu}/\sqrt{u/\nu}$.

\hd{Conditioning on the common factor.}
Write $\lambda=b^2/(1-b^2)$. For any null $j$, conditional on the
whole factor, the two random variables
\[
 B=\frac{(e^\top X_j)^2}{1-b^2},\qquad
 D=\frac{\norm{PX_j}^2}{1-b^2}
\]
are independent sums of squares of unit-variance normals in orthogonal
coordinates. Their degrees of freedom are $1,\nu$ and the squared shift
lengths are $\lambda y^2,\lambda u$. The score squared is $\nu B/D$.
The conditional laws of all null p-values factor and each depends on
$F$ only through $y,u$. Thus the same product law holds after conditioning
only on $y,u,\eps$.

For $d$ degrees and squared shift length $w$, completing the square in
the normal integral gives, for $s<1/2$, the moment generating function
\[
 (1-2s)^{-d/2}e^{ws/(1-2s)}
 =e^{-w/2}\sum_{k=0}^\infty\frac{(w/2)^k}{k!}
                 (1-2s)^{-(d+2k)/2}.
\]
Consequently $B,D$ are mixtures of independent central chi-squares on
$1+2k,\nu+2\ell$ degrees, with independent Poisson indices of means
$\lambda y^2/2,\lambda u/2$. Use fresh indices for each null.

For rank $j$ set $c_j=c_\nu(qj/m)$ and $a_j=\nu/(\nu+c_j^2)$. A hit
means $D/(B+D)\le a_j$. Changing variables in the two central gamma
densities to their sum and this ratio gives a beta density for the
ratio. The conditional hit probability and its mixture are
\begin{equation}
 C_{jk\ell}=I_{a_j}(\nu/2+\ell,1/2+k),\qquad
 F_j(y,u)=\E[C_{jk\ell}\mid y,u].
 \label{eq:mix}
\end{equation}
Here $I$ is the regularized incomplete beta function and
$C_{j00}=qj/m$. By adding independent Poisson increments and independent
central chi-squares, $F_j$ increases with $y$ and decreases with $u$.

\hd{Forcing a null.}
Set one null p-value to zero and let $R=K_{1,i}$ be the resulting
largest crossing. Given the factor, $R$ is independent of that null's
Poisson indices. Use \eqref{eq:restore} and sum over the $m-1$
exchangeable nulls to obtain
\begin{equation}
 \frac{\FDR}{q}=\E\!\left[\frac{(m-1)F_R(y,u)}{qR}\right]
   =\E h_R,\qquad h_j=h_j(k,\ell)=\frac{(m-1)C_{jk\ell}}{qj}.
 \label{eq:pivotmixture}
\end{equation}
Only the forced null's indices remain in this last expression.

\subpage{Bounding the largest crossing on an entire rectangle}\label{app:studentpath}

Use a grid for $0\le y\le6$ of width $1/20$ and for $299\le u\le959$
of width 10. We condition on a point in one rectangle and fix a factor
sign. The following bounds hold uniformly over the rectangle.

\hd{Enclose the null and signal probabilities.}
Compute $F_j$ at its minimizing and maximizing corners, keeping
$0\le k\le20$, $0\le\ell\le96$ in \eqref{eq:mix}. The truncated sum
at the minimizing corner gives $p_j^-$, a lower bound. To the maximizing
sum add
\[
 \Prb\{\mathrm{Pois}(36\lambda/2)>20\}+
 \Prb\{\mathrm{Pois}(959\lambda/2)>96\}
\]
to get an upper bound $p_j^+$. Both omitted tails are below $10^{-16}$.
The same truncation and correction at every rank preserve the ordering.
For the signal, take $i_j^-=1$ if the smallest value of
$\abs{\eps y+\mu}$ is at least $c_j\sqrt{u_{\max}/\nu}$ and zero otherwise.
For $i_j^+$ compare the largest value to $c_j\sqrt{u_{\min}/\nu}$ instead.
Use zero for uncertain lower indicators and one for uncertain upper ones.

\hd{Couple every rank.}
Take $N=m-2$ independent uniforms $V_i$ for the remaining nulls.
An actual crossing at $j$ requires at least $j-1$ hits besides the forced
label. For each null, hits over all ranks are nested and can be represented
by $V_i\le F_j$. Thus the actual event is between
\[
 E_j^\pm=\Big\{\sum_{i=1}^N\ind\{V_i\le p_j^\pm\}\ge r_j^\pm\Big\},
 \qquad r_j^\pm=j-1-i_j^\pm,\qquad j\ge2 .
\]
We need $\Prb(R\ge j)$, a union over ranks $s\ge j$. The single event
$E_j^-$ gives a lower bound $L_j$. For an upper bound put $K=12$.
Group ranks above $K$ into consecutive blocks $[d,v]$, starting at
$d=K+1$, taking $v=\min(m,d+\floor{d/4})$ and restarting at $v+1$.
A crossing in such a block needs $d-2$ other null hits at $v$. Hence
\[
 \Prb(R>K)\le A=\min\!\left(1,\sum_{[d,v]}
                B^+(p_v^+,d-2)\right)
\]
where $B^+(p,r)$ bounds the upper tail at $r$ of a binomial $(N,p)$.

Set $U_K=\min(1,A+B^+(p_K^+,r_K^+))$. Going backwards to $j=2$, set
\[
 U_j=\min\{1,U_{j+1}+\Prb(E_j^+\setminus E_{j+1}^+)\}.
\]
This bounds the union of the upper events from $j$ to $K$ together
with the higher-rank tail. If $r_{j+1}^+=r_j^+$ the difference is empty.
Otherwise the requirement rises by one. Exactly $r=r_j^+$ uniforms must
be at most $p_j^+$ and the rest must exceed $p_{j+1}^+$, giving probability
$\binom Nr(p_j^+)^r(1-p_{j+1}^+)^{N-r}$. This argument uses the same
uniforms at adjacent ranks and permits any number of later crossings.

Compute $L_j$ by subtracting the lower binomial masses from one.
For $B^+$ use one if $r=0$ or $z=(N-r)p/((r+1)(1-p))$ cannot be shown
below one. Otherwise cap the mass at $r$ divided by $1-z$ at one.
Successive mass ratios decrease, proving the geometric bound.

\subpage{Integrating the bound without sampling}

For each rectangle average $L_j,U_j$ over the two factor signs, reusing
the symbols for these averages. The weights of the forced null in
\eqref{eq:pivotmixture} are independent of that sign conditional on
$y,u$. For fixed $k,\ell$ define $D_j=h_j-h_{j+1}$ and
$D_j^\pm=\max(\pm D_j,0)$. The signs of the differences can vary with
the indices. We retain both signs in the inequality
\[
 h_R\ \ge\ h_2+D_1\ind\{R=1\}
      -\sum_{j=2}^{K-1}D_j\ind\{R\ge j+1\}
      -h_K\ind\{R>K\}.
\]
For $R\le K$ this is equality by telescoping. Above $K$ the right side
vanishes. Taking conditional expectations, a lower bound valid throughout
the rectangle is
\begin{align}
 B_{k\ell}={}&h_2+D_1^+(1-U_2)-D_1^-(1-L_2)\nonumber\\
 &-\sum_{j=2}^{K-1}\{D_j^+ U_{j+1}-D_j^- L_{j+1}\}-h_K A .
 \label{eq:studentLB}
\end{align}

\hd{Rectangular weights.}
For $x\sim\chi^2_d$ and a conditional Poisson count with mean
$\lambda x/2$, the joint mass of $x\in[l,r]$ and count $a$ is
\[
 W_{d,a}(l,r)=
 \frac{\Gamma(d/2+a)\lambda^a}{\Gamma(d/2)a!(1+\lambda)^{d/2+a}}
 \left[P\!\left(d/2+a,\frac{(1+\lambda)x}{2}\right)\right]_{l}^{r} ,
\]
where $P$ is the regularized lower incomplete gamma function. This follows
by multiplying the densities and rescaling $x$. For each rectangle sum
\eqref{eq:studentLB} times $W_{1,k}$ on its squared $y$ interval and
$W_{\nu,\ell}$ on its $u$ interval. Keep only the indices used on the
preceding page. All discarded \emph{pivot} contributions are nonnegative
by \eqref{eq:pivotmixture}. The other nulls required upper as well as
lower bounds and were treated separately.

\hd{Interval calculation.}
The script \texttt{verify\_bh.py} uses 192-bit Arb arithmetic. It brackets
each $a_j$ by adjacent multiples of $2^{-88}$ using $C_{j00}=qj/m$.
For $g=x^a(1-x)^b/\mathrm{B}(a,b)$, integration by parts gives
\[
 I_x(a+1,b)=I_x(a,b)-g/a,\qquad I_x(a,b+1)=I_x(a,b)+g/b .
\]
Update $g$ by the beta recursion. For the weights, start from
$P(1/2,x)=\operatorname{erf}(\sqrt x)$ and use
$P(a+1,x)=P(a,x)-x^a e^{-x}/\Gamma(a+1)$. Outward rounding over the
7,920 rectangles gives the following enclosures for the lower sums.
\[
\begin{array}{c|cc}
 q &\text{lower endpoint}&\text{upper endpoint}\\ \hline
 .01&1.00051661&1.00051662\\
 .05&1.00053095&1.00053096
\end{array}
\]
The endpoints enclose the computed sums, with no upper bound asserted
for $\FDR/q$. Both intervals lie above $1.0005$, proving
Proposition~\ref{prop:bh}.\fin

\secpage{Two fitted conditional rules under a global null}\label{app:plugin}

We prove Proposition~\ref{prop:plugin}. Write $d=T-1$ and $q=1/20$.
The Student statistics are independent, so the transformed scores in
Appendix~\ref{app:comparisons} are independent standard normals.
Each statistic depends only on the sample mean and the length of the
centered residual. By Gaussian orthogonality and spherical symmetry
the two normalized residuals are independent uniform directions in
dimension $d$, independent of both statistics. Their inner product
is the fitted correlation. Fixing the first direction and writing
the second as a normalized standard Gaussian gives
\[
 s=|\widehat\rho|,\qquad \Prb(s\le t)=I_{t^2}(1/2,(d-1)/2)
 \quad(0\le t\le1).
\]
The sign is fair and independent. Thus the same-panel calculation reduces
exactly to an independent random slope and two normal scores.

\hd{Line probabilities.}
Order the absolute scores as $x\ge y$ and let $\eps$ denote the sign of
the correlation multiplied by both score signs. Reflect the two scores
to positive values and, if needed, reflect the integration variable.
For pivot $x$ the other score on the fitted line becomes
$y+s(Z-\eps x)$, $Z\sim N(0,1)$. Interchange $x,y$ for the other pivot.
Put $P(t)=2\Q(t)$ for $t\ge0$, $z_b=P^{-1}(b)$ and $w=P(|Z|)$. Define
\[
 J(a,b;A)=\Prb\{a<w\le b,\ |y+s(Z-\eps x)|\ge A\}
\]
for $A>0$, taking $J=0$ if $a\ge b$. For $s>0$ the other-score event is
$Z\ge u$ or $Z\le-v$ with $u=(A-y)/s+\eps x$ and $v=(A+y)/s-\eps x$.
For $0\le a<b\le1$, intersecting these disjoint rays with the pivot
interval gives
\[
 2J=R(u)+R(v),\quad
 R(t)=\begin{cases}
 [\min(b,P(t))-a]_+,&t\ge0,\\
 b-a+[b-\max(a,P(-t))]_+,&t<0 .
 \end{cases}
\]
Here $[v]_+=\max(0,v)$ and $R(t)$ decreases with $t$.

\hd{Fitted dBH.}
The trial levels are $\min(2P(x),P(y))$ and $P(y)$. For $c=.9q$ the
union denominator is two when the other p-value is at most $c$ if
$w\le c$ and at most $c/2$ otherwise. On a trial at $\ell$ the pivot
passes BH for $w\le\ell/2$ or for $w\le\ell$ with the other p-value
at most $\ell$. The integrated price is therefore
\[
 \begin{cases}
 \ell/2+\tfrac12 J(\ell/2,\ell;z_\ell)-\tfrac12 J(0,\ell/2;z_c),
     &\ell\le c,\\[2pt]
 \ell/2+J(\ell/2,\ell;z_\ell)
 -\tfrac12\{J(0,c;z_c)+J(c,\ell;z_{c/2})\},&\ell\ge c .
 \end{cases}
\]
In the first case every hit above $\ell/2$ has denominator two. In the
second case every denominator-two event with $w\le\ell$ gives a hit.
Let $I_i$ require both price at most $q/2$ and level at most $2q$.
The observed denominators are $d_1=1+\ind\{P(y)\le c\}$ and
$d_2=1+\ind\{P(y)\le c\text{ or }P(x)\le c/2\}$. The conditional chance
of rejection is $\min(1,I_1/d_1+I_2/d_2)$, since two provisional labels
always survive and a lone one survives with probability $1/d_i$.

\subpage{A sufficient Lee--Ren event and disjoint lower sums}

For fitted Lee--Ren, use only pivot $x$ and replace its observed
$e(x)D_i(x)$ in the threshold of Appendix~\ref{app:comparisons}
by $e(x)$. This can only raise the price. Restrict to $2\le x\le6$ and set
\[
 A_j=\tfrac13\operatorname{arcosh}(j e^{9/2}/q),\qquad
 z_*(x)=\tfrac13\operatorname{arcosh}(\cosh(3x)/2),\qquad
 b_1=P(A_1),\quad b_2=P(z_*(x)).
\]
Then $e(A_j)=j/q$ for $j=1,2$. The other label joins the base union
when both scores reach $A_1$ in absolute value or when the other
alone reaches $A_2$. Its joint mass with a pivot interval is
\[
 J_E(a,b)=J(a,\min(b,b_1);A_1)+J(\max(a,b_1),b;A_2).
\]
The sufficient hit requires $w\le P(x)$ at denominator one and $w\le b_2$
at denominator two. Weighting by the reciprocal denominator gives
\begin{equation}
  P(x)+\tfrac12\{J_E(P(x),b_2)-J_E(0,P(x))\}\le q/2
  \quad\Longrightarrow\quad\text{a rejection}.
  \label{eq:boostpass}
\end{equation}
Since $z_*'(x)=\sinh(3x)/\sqrt{\cosh^2(3x)-4}>1$, $x-z_*(x)$ decreases
from its value at two to $\log(2)/3$, by the logarithmic formula for
$\operatorname{arcosh}$. This gives simple bounds on $b_2$.

\hd{Integration domain.}
Under this global null FDR equals the chance of any rejection.
For each sign, partition $2\le x\le6$, $0\le y\le x$, $0<s<1$ with
initial widths $1/16,1/2,1/8$ from $2,0,0$, clipping score rectangles
to the order constraint. The ordering factor two cancels the sign
probability $1/2$. Regions outside the domain can be omitted.
Where either decision remains uncertain bisect all three coordinates
up to depth nine, retaining any decision established on a parent.

On a final box use lower scores $a_D\in\{0,1,2\}$ for twice the dBH
rejection probability and $a_L\in\{0,2\}$ for twice the indicator of
\eqref{eq:boostpass}. Count a trial only if it passes throughout the
box and use the larger possible denominator in the pruning probability.
An undecided sufficient boost scores zero.

\hd{Weight of a clipped rectangle.}
For score intervals $X,Y$ let $M(I)$ be the probability of $I$ under
an absolute standard normal. Put $C=X\cap Y$, $X_{\rm hi}=X\cap[\sup Y,\infty)$
and $Y_{\rm lo}=Y\cap[0,\inf X]$. Twice the unsorted mass in the ordered
part of $X\times Y$ is
\[
 2M(X_{\rm hi})M(Y)+2M(C)M(Y_{\rm lo})+M(C)^2 .
\]
The three terms cover the region to the right of $Y$, the part below
the common interval and half its square. Bound this expression below by
$M_{XY}/S^2$ and the absolute correlation interval mass by $M_s/S$,
using the integer scale $S=10^{12}$. For either rule $j=D,L$ we obtain
\begin{equation}
 \FDR_j\ \ge\ \frac{1}{4S^3}\sum_{\text{signs and final boxes}}
                   a_j M_{XY}M_s .
 \label{eq:twointeger}
\end{equation}

\subpage{Rounding and evaluation of the two-null bounds}

The driver \texttt{verify\_plugin.py} builds tables from scratch using
144-bit Arb arithmetic and compiles \texttt{src/two\_nulls.cpp}.
The kernel uses integer arithmetic only. Here are the enclosures used
to evaluate \eqref{eq:twointeger}.

\hd{Score grid.}
For $G=2^{16}$ and $0\le j\le8G$ store integers $P_j$ with
$P_j\le S P(j/G)\le P_j+2$. Check both inequalities, monotonicity of
the lower table and $P_{8G}=0$. Beyond eight use $[0,2]/S$. For a
probability interval $[a,b]/S$, the last $j$ with $P_j\ge b$ and the
first with $P_j+2\le a$ bracket the inverse in grid units. All inversions
require $a>2$. Round the two $A_j$ and the bounds on $x-z_*(x)$ outward
in score units. A difference of probabilities uses a lower left-end
tail minus an upper right-end tail for a lower mass, clipped at zero.

\hd{Prices.}
Divide by the slope interval using signed floor and ceiling. At slope
zero take one-sided bounds from positive slopes, using sentinels beyond
the grid even after shifting by a score. For an upper bound on $J$,
enlarge the pivot interval, use lower ray thresholds and round each
tail in the direction increasing $R$. For a lower bound reverse these
choices. Cap twice the mass by twice the chosen interval length.
When bounding a price above subtract lower bounds, and conversely.
Split any dBH trial interval straddling $c$. A trial with $\ell\le q/2$
always passes because its hit probability is at most $\ell$. Likewise
$b_2\le q/2$ suffices for \eqref{eq:boostpass} since every sufficient
hit has $w\le b_2$. The bounds may be loose at a box boundary. Only
lower scores enter the sum.

\hd{Accumulation.}
Group $a_j M_{XY}$ by dyadic slope interval. For any one bin the score
pieces are disjoint within each sign. Their combined weighted sum is
at most $4S^2$, which fits in an unsigned 128-bit integer.
For $M_s$ apply the beta cdf of Appendix~\ref{app:plugin} at the bin
endpoints, again using integer lower values and upper values two units
higher. Complete the products and sums in arbitrary-precision integers.
The program visits 555,083,556 boxes including internal nodes. If $L$
denotes the right side of \eqref{eq:twointeger}, it verifies these
lower bounds on $\floor{10^9 L/q}$.
\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
Residual dimension & Fitted dBH & Fitted Lee--Ren\\
\midrule
9 & 1,000,597,689 & 1,002,578,580\\
10 & 1,000,272,399 & 1,000,897,085\\
\bottomrule
\end{tabular}
\end{center}
Multiplying by $q/10^9$ proves Proposition~\ref{prop:plugin}. The
driver also checks that the initial subdivision alone falls short and
that a truncated table is rejected.\fin

\section*{AI assistance and review status}
\addcontentsline{toc}{section}{AI assistance and review status}
Erdit Hoxha selected and directed the project. OpenAI Codex (GPT-6), including
parallel agents, developed the arguments, manuscript and verification code
and carried out the computational analyses and internal checks.
Independent human review is pending. The internal checks and numerical
certificates do not constitute peer review.

\end{document}